\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Jump support and relaxation in exact Gibbs dynamics of an XX chain},pdfauthor={Mark Gladden},pdfsubject={C117 / CXS61-12m}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\clip}{clip}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Id}{\mathbf 1}
\newcommand{\cG}{\mathcal G}
\newcommand{\cS}{\mathcal S}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cE}{\mathcal E}
\newcommand{\cV}{\mathcal V}
\newcommand{\KMS}{\mathrm K}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle_{\KMS}}
\newcommand{\dg}{\mathrm d\Gamma}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\newcommand{\cplus}[1]{\left[#1\right]_+}
\newcommand{\Bop}{\mathcal B}
\title{Jump support and relaxation in exact Gibbs dynamics\\of an XX chain}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
How much spatial support does an exactly reversible quantum thermalizer need, and what relaxation can that support sustain? For a connected open XX chain of $N$ spins at any positive inverse temperature, we prove that a primitive KMS-symmetric generator requires an individual jump spanning at least $\lfloor N/2\rfloor+1$ sites. Two jumps attain this threshold, with an unrestricted coherent correction. For odd chains we classify all positive noise at the threshold, allowing arbitrary initial operator degree and parity mixing. On a uniform chain, exact support forces the surviving coefficient vectors to have factorially decaying tails. This produces one density-profile observable with a full-spin gap ceiling $g/\nu\le C N^{-3}$ at fixed temperature and total centered dissipative strength $\nu$. The same observable gives an $\Omega(N^3)$ integrated-strength requirement for arbitrary schedules of such reversible generators, together with a common bounded warm-state witness. A separate comparison adds physical Hamiltonian motion to the same two jumps. For $0<\beta J\le1/2$ and $\nu_N=J/(N+1)^2$, it has $g/\nu_N=\Theta(N^{-3})$ and polynomial arbitrary-state trace mixing. This comparison leaves KMS self-adjointness; an achievable matching rate within the reversible class remains open. The results concern exact physical-spin jump support, not locality of the complete generator or the complexity of implementing it.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Verification scope and substantive AI involvement are specified in Sections~\ref{sec:verification} and~\ref{sec:contributions}.\end{center}
\vspace{0.6em}]
\section{Introduction}\label{sec:intro}
A local update is the basic operation of many classical thermal samplers. For a quantum system, making the Gibbs state stationary and making the evolution reversible can spread an update beyond its original support. The XX chain offers a tractable setting in which to ask for an \emph{exact} support threshold: the target is a free-fermion Gibbs state, but the allowed noise initially consists of arbitrary operators on intervals of physical spins. We ask how small those intervals can be, what relaxation they permit at fixed total dissipative strength, and how the answer changes when physical Hamiltonian motion is added.

The support threshold is sharp. For every connected open XX chain at $\beta>0$, a primitive KMS-symmetric generator needs a jump spanning more than half the chain, and two explicitly constructed jumps attain that support. The conclusion permits overlapping intervals, complex noise, every operator degree, and an unrestricted coherent correction. The mechanism is modular spreading: strict total positivity of a Jacobi exponential~\cite{Schwarz} prevents a nonconstant short-interval operator from remaining in the span of short-interval operators under thermal reversal. Positivity of the noise coefficients prevents cancellation between escaped channels. The attainment construction must also couple to every energy mode; support compatibility alone is insufficient for primitivity.

For odd chains, the threshold admits a complete classification of positive noise. Although its jumps span macroscopically many spins, their coefficient vectors remain localized on the uniform chain. A factorial bound on cofactor ratios, derived using Young-lattice identities~\cite{Stanley}, makes this distinction quantitative. One slowly varying density observable then bounds the gap of \emph{every} admissible reversible generator by $C\nu N^{-3}$. Because this observable is independent of the noise allocation, it also obstructs acceleration by scheduling reversible generators. The conclusion is a rate ceiling; a matching reversible construction is not known.

\paragraph{Relation to existing thermalizers.}
Fagnola and Umanit\`a~\cite{FagnolaUmanita} provide the KMS noise-reversal structure used here; Ding, Li, and Lin~\cite{DingLiLin} give its constructive Gibbs-sampler formulation. Chen, Kastoryano, and Gily\'en~\cite{ChenKastoryanoGilyen} construct exact samplers with spatially quasi-local filtered jumps. Their truncation discussion distinguishes exact detailed balance from an accurate local approximation. Polynomial-time fermionic sampling~\cite{SmidEtAl} and high-temperature rapid mixing~\cite{RouzeEtAl} use other admissible noise families and resource conventions. Our support restriction is a strict zero outside an interval in the \emph{spin} tensor product, and does not rule out those constructions.

The older generalized-conditional-expectation construction of Majewski, Olkiewicz, and Zegarlinski~\cite{MajewskiPreprint} likewise uses Gibbs-dependent operators, which need not retain the support of the site being updated. Its explicitly finite-range examples assume classical potentials. A different line of work asks whether a weak-coupling bath model admits a local Lindblad description preserving conservation laws and thermalization~\cite{TupkaryEtAl,SarmaEtAl}. That microscopic consistency problem differs from our classification of engineered, exactly KMS-symmetric generators with a prescribed target. Even within XX chains, a Gibbs form based on a conserved charge can describe a different target: the local-jump example of Sun and Chen~\cite{SunChen} thermalizes an effective magnetization operator, not the nearest-neighbor XX Hamiltonian used here.

\paragraph{What Hamiltonian motion changes.}
Inverse-cubic relaxation in particular boundary-driven chains is established~\cite{Znidaric}, as is quantum hypocoercive acceleration~\cite{FangLuTong}. Our comparison keeps the target and the same two support-optimal jumps while adding $-i[H,\cdot]$ to their reversible completion. In a fixed temperature window, this turns an exponentially small single-pair gap into a polynomial gap under an explicitly stated strength scaling. The proof uses the complete two-parity normal form of Barthel and Zhang~\cite{BarthelZhang} and controls nonnormality before asserting arbitrary-state trace mixing.

Sections~\ref{sec:model}--\ref{sec:support} establish the model and support theorem. Section~\ref{sec:strict} connects the classified noise to the common slow observable. Section~\ref{sec:scheduling} treats schedules, using the established contraction comparison of Temme et al.~\cite{TemmeEtAl} and Hiai--Ruskai~\cite{HiaiRuskai}. Section~\ref{sec:coherent} gives the separate coherent comparison. Table~\ref{tab:scope} records the assumptions, and the appendices contain the proofs and explicit constants.

\begin{table*}[!t]
\caption{The four principal conclusions. Support always means the span of each physical-spin jump. The coherent correction is included and unrestricted. Constants are independent of $N$ at fixed stated parameters.}\label{tab:scope}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.14\textwidth}p{0.25\textwidth}p{0.25\textwidth}X@{}}
\toprule
Result & Target & Dynamics and resource & Conclusion\\\midrule
Sharp support, Theorem~\ref{thm:support} & Connected open XX chain; $N\ge2$, $\beta>0$ & Primitive strict KMS; arbitrary jump degree/parity & $r_*=\lfloor N/2\rfloor+1$; two jumps attain it.\\[5pt]
Cubic ceiling, Theorem~\ref{thm:cubic} & Odd uniform chain; constant field, fixed $\beta>0$ & All strict-KMS noise with $r\le(N+1)/2$; total strength $\nu>0$ & $g/\nu\le C/(N-1)^3$. No matching lower rate is established.\\[5pt]
Scheduling, Theorem~\ref{thm:schedule} and Sec.~\ref{sec:warm-witness} & Same fixed uniform-chain Gibbs state & Instantaneous strict KMS; integrated strength $\mathcal B$ & Fixed full-trace error below one requires $\mathcal B=\Omega(N^3)$; a common warm witness also exists.\\[5pt]
Coherent comparison, Theorem~\ref{thm:coherent} & Odd uniform chain; zero field, $0<\beta J\le1/2$ & Same two jumps plus $-i[H,\cdot]$; $\nu_N=J/(N+1)^2$ & $g/\nu_N=\Theta(N^{-3})$, hence $g=\Theta(JN^{-5})$; polynomial trace mixing outside strict KMS.\\
\bottomrule
\end{tabularx}
\end{table*}

\section{Model, reversibility, and resources}\label{sec:model}
The physical Hilbert space is $(\C^2)^{\otimes N}$, with sites $j=0,\ldots,N-1$. There is no parity superselection restriction on states or observables. Set
\begin{equation}\label{eq:JW}
c_j=Z_0\cdots Z_{j-1}\frac{X_j+iY_j}{2},\qquad
c(u)=\sum_j\overline{u_j}c_j,
\end{equation}
and $c^\dagger(u)=c(u)^\dagger$, so annihilation is antilinear in $u$. Set $H=\dg(h)=\sum_{ij}h_{ij}c_i^\dagger c_j$. Write $n_j=c_j^\dagger c_j$ and $\widehat N=\sum_j n_j=\dg(I_N)$ for total particle number. Initially $h$ is any Hermitian tridiagonal matrix with nonzero nearest-neighbor entries. An onsite phase gauge makes its hoppings real and positive without changing spin support. All coefficient constructions below use this gauge and can be transported back by that onsite unitary. For $\beta>0$, write
\begin{equation}\label{eq:thermal}
\begin{gathered}
F=e^{-\beta h/2},\qquad q=e^{-\beta H/2},\qquad
\rho=\frac{q^2}{\Tr q^2},\\
\Gamma_\rho(A)=\rho^{1/2}A\rho^{1/2}.
\end{gathered}
\end{equation}
The state generator and its Heisenberg adjoint are
\begin{equation}\label{eq:GKLS}
\begin{split}
\cS(\sigma)&=-i[K,\sigma]+\sum_\alpha L_\alpha\sigma L_\alpha^\dagger-\tfrac12\{R,\sigma\},\\
R&=\sum_\alpha L_\alpha^\dagger L_\alpha,\qquad \cG=\cS^\dagger.
\end{split}
\end{equation}
Strict KMS symmetry means
\begin{equation}\label{eq:strict}
\cS\Gamma_\rho=\Gamma_\rho\cS^\dagger,
\qquad
\ip{A}{B}=\Tr(\rho^{1/2}A^\dagger\rho^{1/2}B).
\end{equation}
In particular, $\cS(\rho)=0$. The target Hamiltonian specifies $\rho$; the motion $-i[H,\cdot]$ is \emph{not} implicitly included in~\eqref{eq:GKLS}.

An individual jump has span at most $r$ when it belongs to the spin algebra of some interval of at most $r$ sites. Let $\cV_r$ be the \emph{linear span} of all such algebras. A sum in $\cV_r$ need not itself have span $r$. The admissibility condition is existence of a GKLS representation with each actual jump individually interval-supported; it is not a restriction on individual terms in a Pauli expansion of a globally supported jump.

Center jumps by their ordinary normalized trace, absorbing the corresponding coherent change into $K$. The dissipative resource is
\begin{equation}\label{eq:strength}
\nu=2^{-N}\sum_\alpha\Tr(\widetilde L_\alpha^\dagger\widetilde L_\alpha),\qquad
\widetilde L_\alpha=L_\alpha-2^{-N}\Tr(L_\alpha)\Id.
\end{equation}
Below jumps are already centered. This total strength is unchanged by isometric mixing of a centered jump family; observable centering instead uses the Gibbs mean. It measures dissipative intensity, not gate cost or a bound on $K$. For comparison with an extensive reservoir budget, setting $\nu=N\gamma$ converts $g=O(\nu N^{-3})$ into $g=O(\gamma N^{-2})$. The cubic exponent below always refers to fixed \emph{total} strength.

Thermal reversal is the antilinear involution
\begin{equation}\label{eq:reversal}
\cJ(L)=qL^\dagger q^{-1}.
\end{equation}
A centered positive noise family is reversed when its completely positive recycling map is unchanged by replacing all $L_\alpha$ with $\cJ(L_\alpha)$. Equivalently, in an independent noise representation the reversed jumps are related by a unitary mixing. For such a family the established canonical coherent completion~\cite[Theorem 18]{FagnolaUmanita}\cite[Theorem 10]{DingLiLin} is
\begin{equation}\label{eq:completion}
Kq+qK=\frac{qR-Rq}{2i}.
\end{equation}
Equivalently, in a many-body energy basis,
\begin{equation}\label{eq:completion-energy}
K_{ab}=\frac i2\tanh\!\left(\frac{\beta(E_a-E_b)}4\right)R_{ab}.
\end{equation}
Equation~\eqref{eq:completion} chooses a representative; adding a scalar to $K$ leaves the generator unchanged. Its support is unrestricted. For quadratic jumps it need not be quadratic; no quadratic dynamical closure is presumed.

A generator is primitive if every spin state converges to the unique faithful state $\rho$. For strict KMS generators, set
\begin{equation}\label{eq:gap}
g=\inf_{\substack{X\ne0\\\Tr(\rho X)=0}}
\frac{\cE_{\KMS}(X)}{\norm{X}_{\KMS}^2},\qquad
\cE_{\KMS}(X)=-\ip{X}{\cG X}.
\end{equation}
The infimum is zero for nonprimitive members. For nonsymmetric generators we instead specify a real-part spectral gap. Throughout, mixing uses the \emph{full} trace norm:
\begin{equation}\label{eq:mixing}
\tmix(\varepsilon)=\inf\{s:\sup_\sigma\norm{e^{s\cS}(\sigma)-\rho}_1\le\varepsilon\}.
\end{equation}
For a primitive strict-KMS generator, a Hermitian gap eigenobservable and an extremal eigenstate give $\tmix(\varepsilon)\ge g^{-1}\log(1/\varepsilon)$, $0<\varepsilon<1$.

\section{Sharp support and its positive cone}\label{sec:support}
\begin{theorem}[Sharp primitive jump support]\label{thm:support}
For every connected open XX chain with $N\ge2$ and $\beta>0$, the minimum possible maximum individual-jump span among primitive strictly KMS-symmetric generators is
\begin{equation}\label{eq:rstar}
r_* = \lfloor N/2\rfloor+1.
\end{equation}
The coherent correction is unrestricted. Two jumps suffice to attain this bound.
\end{theorem}

Thus for seven sites no family of three-site jumps can be primitive and strictly KMS symmetric, while two four-site jumps suffice. These are statements about the noise representation; they do not make the complete generator four-site local.

The lower bound is stronger than a failure of a selected local bath. For every $r$-site interval $W$ and $N\ge2r$,
\begin{equation}\label{eq:intersection}
q\Bop(W)q^{-1}\cap\cV_r=\C\Id.
\end{equation}
The exactness is essential: at $\beta=0$, $F=I$ and onsite depolarizing noise is primitive and reversible. The positive-temperature theorem gives no error lower bound for truncating small tails. Its support threshold concerns exact zeros.

This concerns arbitrary complex spin operators of every degree and parity. Positivity of the projected KMS Choi defect then rules out cancellation among channels. Appendix~\ref{app:support} proves this statement, including the Jordan--Wigner prefixes of interior odd operators.

For attainment, choose positive integers $a+b=N+1$ with $a=\lceil N/2\rceil$ and $b=\lfloor N/2\rfloor+1$. Every maximal minor of the $(a-1)\times a$ matrix
\begin{equation}\label{eq:cofactor-matrix}
M=F[\{b,\ldots,N-1\},\{0,\ldots,a-1\}]
\end{equation}
is nonzero. Its signed cofactors define a nonzero $u$, supported on the first $a$ sites, for which $v=Fu$ is supported on the first $b$. The jumps
\begin{equation}\label{eq:pair}
L_-=c(u),\qquad L_+=c^\dagger(v)
\end{equation}
exchange under $\cJ$ and have total strength $(\norm{u}^2+\norm{v}^2)/2$. Completion~\eqref{eq:completion} gives strict symmetry. The selected cofactor vector overlaps \emph{every} energy mode. This is proved by boundary Krylov spaces and a zero count, not assumed from a nonzero kernel. It implies primitivity on the full spin algebra.

An exact three-spin example in Appendix~\ref{app:support} makes the role of the completion concrete: its two jumps have spin span two, whereas $K=-9i(c_0^\dagger c_2-c_2^\dagger c_0)$ has span three. The example concerns support and stationarity, at a different temperature from Section~\ref{sec:coherent}.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{support_geometry.pdf}
\caption{Physical support in the attained seven-site example of Theorem~\ref{thm:support}. The cofactor construction selects $u$ and $Fu$ on the first four sites, giving the two jumps in~\eqref{eq:pair}. Bars show interval support only, not coefficient sizes. The coherent correction is unrestricted; the diagram does not assert locality of the full generator.}\label{fig:support-geometry}
\end{figure}

\subsection{A primitive pair can still be exponentially slow}
Let $\epsilon_i$ be the simple eigenvalues of $h$, $f_i=e^{-\beta\epsilon_i/2}$, and $\alpha_i=\langle\phi_i,u\rangle$. The $N\times N$ drift matrix entering the pair's covariance equation is similar to $-B$, where
\begin{equation}\label{eq:Cauchy}
B_{ij}=\frac{d_i\overline{d_j}}{f_i+f_j},\qquad
d_i=\alpha_i\sqrt{f_i(1+f_i^2)}.
\end{equation}
The Cauchy matrix is positive definite and $\Tr B=\nu$. The full quasi-free spectrum, including odd observables~\cite[Propositions 4--6]{BarthelZhang}, gives $g=\lambda_{\min}(B)$, not $2\lambda_{\min}(B)$. Cauchy inversion yields
\begin{equation}\label{eq:pair-ceiling}
\frac g\nu\le\frac1N\tanh^{2(N-1)}\!\left(\frac{\beta W_1}{4}\right),
\end{equation}
where $W_1=\max_i\epsilon_i-\min_i\epsilon_i$. This ceiling is for one reversed pair; it is not an exponential obstruction for all support-optimal generators. Appendix~\ref{app:support} gives the exact gap bounds and a three-spin check.

\subsection{All allowed noise at odd sharp support}
For the rest of this section take $N=2m+1\ge3$, $r=m+1$, and intervals $I_a=\{a,\ldots,a+m\}$, $0\le a\le m$. Define ordinary-trace-centered quadratics
\begin{equation}\label{eq:Q}
Q(M)=\dg(M)-\tfrac12\Tr(M)\Id.
\end{equation}
For every ordered pair $(a,b)$ there is a rank-one coefficient direction $M_{ab}$ supported on $I_a\times I_a$, with
\begin{equation}\label{eq:Qpair}
Q_{ab}=Q(M_{ab}),\qquad \cJ(Q_{ab})=Q_{ba}.
\end{equation}
The $r^2$ directions are independent, even though their spin intervals overlap.

\begin{proposition}[Complete sharp-support noise cone]\label{prop:cone}
In an admissible positive KMS noise family, every centered even jump component is a number-conserving quadratic. Odd noise occurs only in the two boundary loss/gain spaces. In independent coordinates the complete positive noise cone is
\begin{equation}\label{eq:cone}
\mathbb S_+^3(\R)\times\mathbb S_+^3(\R)
\times\R_+^{\,r(r+1)/2-2}.
\end{equation}
This includes parity-mixed jumps and arbitrary initially allowed operator degree. At fixed total strength, maximizing the full-spin gap is equivalent to maximizing it over the simplex of $r(r+1)/2+2$ normalized generators consisting of the even loops/cross-pairs and the two boundary pairs.
\end{proposition}

Here $\mathbb S_+^3(\R)$ is the cone of real symmetric positive-semidefinite $3\times3$ matrices. The two matrix blocks mix a reversed boundary pair with its boundary loop. The scalar factors encode one weight for each remaining loop or reversed cross-pair; they do not represent arbitrary correlations between overlapping intervals. At the right boundary the physical loss/gain directions in the left-to-right convention are
\begin{equation}\label{eq:right-pair}
A_R=\Pi c(u_R),\qquad B_R=-\Pi c^\dagger(Fu_R),\qquad
\Pi=(-1)^{\widehat N}.
\end{equation}
The minus sign is relevant to parity-mixed correlations. The scalar rays in~\eqref{eq:cone} consist of the interior loops and equal-weight reversed cross-pairs.

Appendix~\ref{app:cone} proves exhaustiveness. Number twirling preserves support, strength, target, and symmetry, and cannot decrease the variational gap. It therefore gives the simplex reduction; it does not preserve every eigenvalue or solve the optimization. The quadratic jumps are generally non-Hermitian. Barthel and Zhang's closure theorem for \emph{Hermitian} quadratic jumps does not turn this simplex into a covariance problem~\cite{BarthelZhang}.

There is also a general charge-injection limit before imposing uniform couplings. Let $\nu_{\rm odd}$ be the strength in the odd parts of the jumps and
\begin{equation}\label{eq:charge-ceiling}
\chi_\beta=\Var_\rho(\widehat N)=\tfrac14\sum_j\sech^2(\beta\epsilon_j/2),
\qquad g\le\frac{\nu_{\rm odd}}{2\chi_\beta}.
\end{equation}
Only the boundary odd noise changes particle number. This gives an $O(\nu_{\rm odd}/N)$ ceiling when the absolute one-particle energies are bounded, including their onsite shift. It is not a bandwidth-only estimate. Appendix~\ref{app:cone} gives the short variational proof.

The classification will be used to bound one common observable on every allowed component; no solution of the full gap optimization is needed.

\section{Uniform-chain relaxation limits}\label{sec:strict}
Take $N=2m+1\ge3$ and
\begin{equation}\label{eq:uniform}
h=J A_N+\epsilon_0 I,\qquad J>0,
\end{equation}
where $A_N$ is the open-path adjacency matrix. Write
\begin{equation}\label{eq:parameters}
L=N-1,\quad \tau=\beta J/2,\quad z=\beta(|\epsilon_0|+2J).
\end{equation}
Here $L$ is a length, not a jump. All asymptotic constants below are at fixed $\beta,J,\epsilon_0$ with $\beta>0$.

\subsection{Localization forced by exact support}
Let $v_{ab}$ be a unit compatible vector supported on $I_a$ whose image under $F$ lies in $I_b$. Choose its entries positive in the positive-hopping convention. With $p=a+b$,
\begin{equation}\label{eq:factorial}
\frac{|v_{ab}(j)|}{|v_{ab}(p)|}
\le e^{3\tau^2/2}\frac{\tau^{|j-p|}}{|j-p|!}.
\end{equation}
The same bound holds for the reversed partner about the same center. Consequently
\begin{equation}\label{eq:mu}
\sum_j(j-p)^2|v_{ab}(j)|^2\le\mu(\tau),\qquad
\mu(\tau)=2\tau^2e^{3\tau^2}I_0(2\tau),
\end{equation}
where $I_0(2\tau)=\sum_{k\ge0}\tau^{2k}/(k!)^2$.

The estimate is uniform in chain length and in the two interval labels. Entrywise decay of $F$ alone would not control normalized cofactors and is insufficient here. Appendix~\ref{app:localization} compares the relevant minors using exclusion paths, a finite Young rectangle, and Stanley's differential-poset identities~\cite{Stanley}. Thus the macroscopic support of a compatible jump does not imply a spatially broad coefficient vector.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{localization_profile.pdf}
\caption{The geometry behind the cubic ceiling, illustrated at $N=17$ and $\beta J=1/2$. (a) A compatible vector on $I_2$ is thermally mapped into $I_5$; the common localization center is $p=2+5=7$. (b) High-precision evaluation of the retained cofactor construction and the factorial envelope in Eq.~\eqref{eq:factorial}. Exact zeros outside the respective intervals are omitted from the logarithmic plot. (c) The parabolic density profile used for every allowed noise allocation. The vanishing endpoint coefficients suppress the charge-changing boundary pairs, while small adjacent differences suppress the conserving rays. The figure illustrates existing formulas; it is not evidence for an all-size exponent.}\label{fig:mechanism}
\end{figure*}

\subsection{A common profile for the entire positive cone}
Use
\begin{equation}\label{eq:profile}
f_j=\frac{j(L-j)}{L^2},\qquad
X_f=\dg(\diag f)-\Tr[\rho\dg(\diag f)]\Id.
\end{equation}
This observable is independent of the reservoir weights. Its Rayleigh quotient compares the small energy cost of a localized jump acting on a smooth density profile with an extensive KMS variance. Let $b_N$ be the explicit bound in Appendix~\ref{app:forms}, Eq.~\eqref{eq:bN}, and put
\begin{equation}\label{eq:C}
C(\tau,z)=\cosh^2(z/2)\{2048\mu(\tau)+9[\cosh(4\tau)-1]^2\}.
\end{equation}
\begin{theorem}[Complete-class cubic ceiling]\label{thm:cubic}
For every strictly KMS-symmetric generator with individual jump span at most $(N+1)/2$ and target~\eqref{eq:uniform},
\begin{equation}\label{eq:rayleigh}
\cE_{\KMS}(X_f)\le\nu b_N\norm{X_f}_{\KMS}^2,
\qquad b_N\le\frac{C(\tau,z)}{(N-1)^3}.
\end{equation}
The energy statement includes $\nu=0$ and does not require primitivity. For $\nu>0$ it is equivalently a bound on the strength-normalized Rayleigh quotient. If the generator is primitive, then
\begin{equation}\label{eq:cubic}
\frac g\nu\le b_N,\qquad
\nu\tmix(\varepsilon)\ge\frac{\log(1/\varepsilon)}{b_N}.
\end{equation}
\end{theorem}

The physical mechanism, illustrated in Fig.~\ref{fig:mechanism}, is a bounded spatial second moment for every admissible ray. The profile varies by at most $1/L$ per bond and vanishes at the endpoints, so its stationary commutator energy is at most $8\nu\mu/L^2$. Its actual KMS variance is extensive. These facts alone are \emph{not} yet a KMS Rayleigh bound: the stationary and KMS forms differ. Appendix~\ref{app:forms} retains the exact multiplier $\cosh[(\beta/2)\ad_h]$, controls the profile's double commutator, and uses a dimension-independent parent norm. The full coherent completion is included. No invariant quadratic dynamical subspace is required.

\subsection{More than one slow direction}
The same form argument yields a spectral counting statement. For real profiles vanishing at both endpoints,
\begin{equation}\label{eq:Lipschitz}
\cE_{\KMS}(X_f)\le K(\tau)\nu
\max_j|f_{j+1}-f_j|^2,
\end{equation}
with an explicit dimension-independent $K(\tau)$ in Appendix~\ref{app:modes}. Put $\mathcal A=8\pi^2K(\tau)\cosh^2(z/2)$. For a primitive generator, if the eigenvalues of the positive full KMS parent are ordered as $0=\lambda_0\le\lambda_1\le\cdots$, including multiplicities, then
\begin{equation}\label{eq:band}
\frac{\lambda_k}{\nu}\le\frac{8\mathcal A}{3}\frac{k^2}{L^3},
\qquad 1\le k\le m.
\end{equation}
This follows from sine-profile trial spaces, their true KMS Gram matrix, and min--max. It is not a matching dispersion relation, nor an identification of a momentum eigenmode. Variational hydrodynamic spectral methods already have a substantial Lindbladian literature~\cite{OgunnaikeEtAl}; the bound here is uniform over the complete support-constrained positive cone.

\section{Scheduling does not remove the strict-class limit}\label{sec:scheduling}
Let $\cG_s$ be a piecewise continuous schedule of admissible strict-KMS generators for the same uniform chain, temperature, and state $\rho$. Each instant may be nonprimitive. Let $\Phi$ be the chronological state channel, and charge the integrated strength
\begin{equation}\label{eq:budget}
\mathcal B=\int \nu(s)\,ds.
\end{equation}
Finite-dimensional integrable limits are admitted. Extra Hamiltonian drives, unitary kicks, ancillas, feedback, and changes of target are not. An externally randomized schedule must be state-independent; then $\Phi$ denotes the averaged channel and $\mathcal B$ its expected budget.

\begin{theorem}[Arbitrary-input budget bound]\label{thm:schedule}
Under these assumptions,
\begin{equation}\label{eq:schedule-error}
e(\Phi):=\sup_\sigma\norm{\Phi(\sigma)-\rho}_1
\ge\cplus{\frac{1-b_N\mathcal B/2}{1+b_N\mathcal B/2}}^2.
\end{equation}
Thus $e(\Phi)\le\varepsilon<1$ requires
\begin{equation}\label{eq:schedule-budget}
\mathcal B\ge\frac{2}{b_N}\frac{1-\sqrt\varepsilon}{1+\sqrt\varepsilon}
\ge\frac{2L^3}{C(\tau,z)}\frac{1-\sqrt\varepsilon}{1+\sqrt\varepsilon}.
\end{equation}
\end{theorem}

A static gap bound alone does not establish this statement for noncommuting products. The essential input is the \emph{same} profile~\eqref{eq:profile} at every instant. In common KMS coordinates its unit vector $x$ satisfies $\langle x,A_sx\rangle\le b_N\nu(s)$ for positive parents $A_s$. The evolution $\dot U=-A_sU$ obeys an energy inequality controlling the signed overlap $\operatorname{Re}\langle x,Ux\rangle$. The conversion from a KMS singular norm to trace contraction is established prior art: Temme et al., Theorem~14~\cite{TemmeEtAl}, and Hiai--Ruskai, Theorem~4.4~\cite{HiaiRuskai}. Appendix~\ref{app:schedules} gives the short argument and the averaging step for randomized schedules. No general new contraction theorem is claimed.

\subsection{One prescribed warm state for all low-budget schedules}\label{sec:warm-witness}
The worst-case state in~\eqref{eq:schedule-error} may depend on $\Phi$. A separate statement fixes the state and readout \emph{before} the schedule. Appendix~\ref{app:schedules} constructs a centered clipped density observable $Y$ and constants $M_*,c_*>0$, depending only on the fixed temperature parameters, for which
\begin{equation}\label{eq:warmstate}
\sigma_N=\rho^{1/2}(\Id+Y/M_*)\rho^{1/2},\qquad O_N=Y/M_*
\end{equation}
are a state and a norm-at-most-one readout independent of the schedule. They obey
\begin{equation}\label{eq:warm}
0\le\sigma_N\le2\rho,\qquad
\norm{\Phi(\sigma_N)-\rho}_1\ge c_*
\quad\text{if }\mathcal B\le\frac{1}{8b_N}.
\end{equation}
The quantifier is stronger here: one state and readout work for \emph{all} schedules below this budget, rather than choosing an adverse state after each schedule. The constants are specified in Eq.~\eqref{eq:warmconstants}; Appendix~\ref{app:schedules} gives the construction of $Y$ and the clipping estimate~\eqref{eq:Fclip}.
The same readout detects the lower bound. The state commutes with total particle number but need not commute with $\rho$ or be Gaussian. Efficient preparation is not established. The proof uses Klich's finite-Fock determinant formula~\cite{Klich}, a nonnegative-profile concentration estimate, and clipping in the actual KMS norm. It assumes neither that clipping decreases Dirichlet energy nor that a small KMS vector automatically gives a bounded physical witness.

\section{A coherent-assisted comparison}\label{sec:coherent}

The next construction changes a material assumption. Take odd $N\ge3$, zero onsite fields, and $h=JA_N$ with
\begin{equation}\label{eq:window}
b=\beta J\in(0,1/2].
\end{equation}
This temperature window is fixed independently of $N$. Let $u$ be the unit sharp-prefix cofactor vector of Section~\ref{sec:support}, $v=Fu$, and $\nu_0=(1+\norm v^2)/2$. Normalize the two jumps by $\ell_-=c(u)/\sqrt{\nu_0}$, $\ell_+=c^\dagger(v)/\sqrt{\nu_0}$, and let $\mathcal D_0$ be their strength-one strict-KMS generator including its canonical $K_0$. Consider
\begin{equation}\label{eq:coherent-generator}
\mathcal L_{\nu,\omega}=\nu\mathcal D_0-i\omega[H,\cdot].
\end{equation}
The actual coherent term is $\nu K_0+\omega H$; $K_0$ is not deleted. For $\omega\ne0$, the target remains exactly $\rho$, but the full generator is no longer KMS self-adjoint. It satisfies detailed balance only after subtracting the stated Hamiltonian commutator.

With $\tau=b/2$, define
\begin{align}
\eta_\tau&=e^{3\tau^2/2}[(1+\tau)e^\tau-1]<1,\label{eq:eta}\\
D_\tau&=1+e^{3\tau^2}[I_0(2\tau)-1],\nonumber\\
a_b&=e^{-2b}(1-\eta_\tau)^2/D_\tau,\qquad
c_b=e^{2b}(1+\eta_\tau)^2.\label{eq:abcb}
\end{align}
\begin{theorem}[Same-jump polynomial relaxation outside strict KMS]\label{thm:coherent}
Set $\omega=1$ and $\nu_N=J/(N+1)^2$. The full-spin real-part spectral gap of~\eqref{eq:coherent-generator} satisfies
\begin{equation}\label{eq:coherent-gap}
\frac{4a_b}{(N+1)^3}\le\frac{g}{\nu_N}
\le\frac{3\pi^2c_b}{(N+1)^3}.
\end{equation}
Moreover, putting $\Lambda_N=8N\sqrt{\cosh b}$,
\begin{equation}\label{eq:coherent-mixing-error}
\sup_\sigma\norm{e^{s\mathcal L_{\nu_N,1}}(\sigma)-\rho}_1
\le\min\{2,\,8^N\Lambda_N^{4N}e^{-gs}\}.
\end{equation}
In particular,
\begin{equation}\label{eq:coherent-mixing}
\tmix(\varepsilon)\le\frac{(N+1)^5}{4a_bJ}
\left[N\log8+4N\log\Lambda_N+\log\frac1\varepsilon\right].
\end{equation}
\end{theorem}

At fixed $b$, the physical gap is $\Theta_b(JN^{-5})$, and the sufficient mixing time is $O_b(J^{-1}[N^6\log N+N^5\log(1/\varepsilon)])$. In the strength-normalized clock the gap is inverse cubic. These are distinct resource statements. Holding $\nu$ fixed instead would make the sufficient separation condition require a Hamiltonian multiplier of order $\nu N^2/J$.

The normalized cubic rate has a boundary-mode origin. The sharp-prefix cofactor is localized near the left endpoint. Its squared overlap with each standing wave is comparable to that wave's endpoint probability, $2\sin^2[k\pi/(N+1)]/(N+1)$. The smallest probabilities, at the energy-band edges $k=1,N$, are of order $N^{-3}$. Choosing $\nu_N=J/(N+1)^2$ makes the dissipative perturbation smaller than the minimum energy spacing. This is a sufficient regime for the proof, not evidence that such weak dissipation is necessary for polynomial relaxation.

The proof has three ingredients. First, factorial localization gives a \emph{relative} overlap bound with every standing wave, including the weakest boundary modes. Second, a positive-semidefinite Schur-complement estimate controls the nonasymptotic drift perturbation by its diagonal weight. Third, the complete two-parity superladder basis of Barthel and Zhang~\cite{BarthelZhang} gives an explicit norm bound for the nonnormal semigroup. A spectral gap alone is not used as a mixing estimate. Appendix~\ref{app:coherent} supplies the details.

For the same pair without the additional commutator,~\eqref{eq:pair-ceiling} gives $g_{\rm strict}/\nu\le N^{-1}\tanh(b)^{2(N-1)}$. The contrast illustrates the role of coherent transport at fixed target and jump support. Related exact fermionic studies distinguish the inverse gap from trace-distance mixing and the relaxation of particular observables~\cite{Vernier2020}. Our conservative eigenbasis estimate does not identify a cutoff or a sharp mixing exponent. It does not contradict Theorems~\ref{thm:cubic} or~\ref{thm:schedule}, and it is not a matching achievable rate for their strict-symmetry class. Nor does it show a fully local generator: $K_0$ may extend beyond the jump interval.

\section{Discussion}\label{sec:discussion}
The central distinction is between exact support and dynamical reach. Strict KMS symmetry forces a jump to span more than half a connected XX chain, yet on a uniform chain its compatible coefficients can remain sharply localized. The complete positive cone then shares a slow density profile. Neither a large support interval nor freedom to redistribute the dissipative strength removes this reversible bottleneck.

The main open question is a matching, or otherwise inverse-polynomial, \emph{full-spin lower gap} within the complete strict-KMS cone at fixed temperature. The cubic ceiling does not settle it. The exponential obstruction for one reversed linear pair does not automatically extend to distributed cross-interval noise. Conversely, finite-size gap improvements, primitive kernels, and a fast compressed particle-number chain do not establish coercivity on all spin operators. The coherent comparison resolves a different question by adding an antisymmetric part in the KMS geometry.

The assumptions narrow along the argument: arbitrary connected open chains for sharp support; odd uniform paths for the quantitative ceiling; zero field and $0<\beta J\le1/2$ for the coherent lower rate. Rates for disordered, interacting, periodic, or even chains remain outside these results. The change at $\beta=0$ concerns exact support and gives no truncation-error bound. Physical mixing time likewise does not determine gate cost or locality of the full coherent correction.

\section{Verification scope}\label{sec:verification}
The 67 accepted Lean modules through Original--DRE12 support selected results: finite-Fock KMS Wick identities, thermal-metric bounds, the stationary commutator identity, and restricted real-Hermitian form conversion with its positive integral. It does not formally prove the sharp-support theorem, complete cone, factorial localization, all-size rate and scheduling results, or coherent mixing theorem. Those analytic arguments are supplied in Appendices~\ref{app:support}--\ref{app:coherent}. Some formal full-gap interfaces retain kernel and coercivity premises and do not solve the open lower-gap problem. The October 18 cold build and audit bind their historical dependency manifest. The manifest recorded in the November 7 readback differs. This edition uses the saved receipts.

The saved November 7 review records 898 assertions from coherent mixing and perturbation checks and figures regenerated from retained data and formulas. These finite checks support conventions and illustrative cases, not all-size theorems. The companion assessment separates these executions from inherited evidence and records the historical formal-build scope.

\section{Research method and contributions}\label{sec:contributions}
Mark Gladden directed and orchestrated the AbPh research through EQP AI, an independent research laboratory. AI systems contributed substantively to exploration, derivations, proof drafts, code, literature comparison, criticism, formalization, and writing. Repeated internal development, critic, blind-review, and scoped Lean passes, including this additional AI assessment, are not independent external human peer review. This revision incorporates no new scientific strengthening; restored proof details and current checks are identified in the companion change log.

\section*{Acknowledgments and availability}
The author acknowledges the cited researchers and contributors to Lean and mathlib; citation implies neither participation nor endorsement. The private companion contains editable sources, assessment, selected unchanged derivations, accepted formal evidence, and a version index.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\renewcommand{\theHequation}{\thesection.\arabic{equation}}
\section{Sharp support, primitive attainment, and the pair gap}\label{app:support}
\setcounter{equation}{0}
This appendix proves Theorem~\ref{thm:support} and Eq.~\eqref{eq:pair-ceiling}. Work first in the real positive-hopping gauge and put $s=\beta/2$. All assertions about physical support are then transported back by the onsite unitary. Write $E_W=\operatorname{span}\{e_j:j\in W\}\subset\C^N$ for a coordinate subspace. The proof separates three steps: exclusion below the threshold, a cofactor construction at the threshold, and a full-algebra primitivity argument.

\subsection{Exterior coordinates and total positivity}
For increasing index sets $C,D$, let $\Gamma(C,D)$ be the completely antisymmetrized product of the ordered list
$((\sqrt2c_j^\dagger)_{j\in C},(\sqrt2c_j)_{j\in D})$:
$\operatorname{Alt}(A_1,\ldots,A_k)=(k!)^{-1}\sum_{\pi}\operatorname{sgn}(\pi)A_{\pi(1)}\cdots A_{\pi(k)}$,
with the empty product equal to $\Id$.
At a single paired site this gives $2n_j-\Id$, rather than $2n_j$.
These operators form an orthonormal complex basis for normalized Hilbert--Schmidt inner product. Up to fixed ordering signs, they are the tensor-product basis with single-site factors $\Id,Z_j,\sqrt2\sigma_j^+,\sqrt2\sigma_j^-$. Thus membership in a physical interval algebra can be tested coefficient by coefficient. In fixed creator/annihilator cardinalities $(P,Q)$, conjugation by $q$ has coefficient matrix
\begin{equation}\label{eq:Atransfer}
\Gamma(C,D)\longmapsto\sum_{C',D'}
\det F[C',C]\det F^{-T}[D',D]\,\Gamma(C',D').
\end{equation}
The centered antisymmetrization prevents contractions into lower sectors. Each basis vector has a definite physical spin support; sectorwise cancellation cannot remove a coefficient outside $\cV_r$.

For an interval $W=[a,b]$, a local even input has both labels inside $W$. A local odd input has the prefix $\{0,\ldots,a-1\}$ in \emph{both} labels and no label above $b$. For even total degree, the smallest interval containing the physical support is the hull of $C\cup D$. For odd total degree, physical site $0$ is absent exactly when $0\in C\cap D$, whereas physical site $N-1$ is absent exactly when $N-1\notin C\cup D$. These statements follow directly from~\eqref{eq:JW}, with the paired label canceling its parity string.

Schwarz's Jacobi-exponential theorem~\cite[Theorem 3]{Schwarz} gives strict positivity of all ordered minors of $e^{sh}$ for $s>0$. With $S=\diag((-1)^j)$, the matrix $-ShS$ still has positive off-diagonal entries, even with arbitrary onsite fields. Hence $e^{-sh}=S e^{s(-ShS)}S$ also has all square minors nonzero. This establishes the needed property for $F$ and $F^{-T}$ without assuming a zero-field anticommutation relation.

We use the elementary full-spark consequence: a nonzero vector in the column space of an $N\times r$ matrix with all $r$-row minors nonzero has at least $N-r+1$ nonzero coordinates. Indeed, $r$ zero coordinates would give an invertible homogeneous $r\times r$ system for its coefficient vector.

\subsection{No nonconstant local operator survives below the threshold}
Assume $N\ge2r$ and suppose $Y=qAq^{-1}\in\cV_r$ for $A\in\Bop(W)$ with $|W|=r$. Consider one nonzero centered even sector of $Y$. Let $j_0$ be the least site occurring in any nonzero coefficient. Keep an occurrence of $j_0$ fixed and vary a different creator or annihilator slot in a nonzero coefficient. Fix all other indices of that coefficient and extend the varying slot antisymmetrically to every site index. Expansion of the determinants in~\eqref{eq:Atransfer} along that slot makes the resulting nonzero vector belong to $FE_W$ or $F^{-T}E_W$. Minimality makes it zero below $j_0$; locality makes it zero above $j_0+r-1$. Thus it has at most $r$ nonzeros, contrary to full spark, which requires at least $N-r+1\ge r+1$. The argument includes pure sectors and the paired $(1,1)$ sector.

For a proper-interior odd input, its prefix gives
$(Fe_i)\wedge Y=0$ in the creator factor for $i<a$. For $j>b$, the absence of $j$ from the input creator labels gives $\iota_{F^{-T}e_j}Y=0$ in that same factor, since $(F^{-T}e_j)^T F=e_j^T$. If all output coefficients omitted $N-1$, projection of the wedge identity onto creator labels containing $N-1$ would give $F_{N-1,i}e_{N-1}\wedge Y=0$. That entry is nonzero, and insertion is injective on tensors omitting $N-1$, a contradiction. If all output coefficients omitted physical site $0$, every creator label would contain $0$. Write $Y=e_0\wedge Y_0$ and project the contraction identity onto labels omitting $0$. The result is $(F^{-T})_{0j}Y_0=0$, again impossible. Thus some coefficient touches each endpoint, although they need not be the same coefficient.

Let the fixed global exterior degrees be $(P,Q)$. A coefficient touching the left endpoint and lying in $\cV_r$ has $P,Q\le r$. A coefficient touching the right endpoint must contain all of $\{0,\ldots,N-r-1\}$ in both labels, so $P,Q\ge N-r$. For $N>2r$ these inequalities are inconsistent. For $N=2r$ they force $P=Q=r$, contradicting odd total degree.

For a left-boundary odd input, take all output labels in $B=\{r,\ldots,2r-1\}$. Every such odd output has a physical parity prefix at $0$ and a nontrivial site beyond $r-1$, hence is forbidden. The selected transfer block is
\begin{equation}
\bigwedge^P F[B,W]\ \otimes\ \bigwedge^Q F^{-T}[B,W].
\end{equation}
Both underlying $r\times r$ matrices are invertible, as are their exterior powers, including degree zero. The whole odd input sector is therefore detected. Physical reflection proves the other boundary case. Only the scalar sector remains, proving~\eqref{eq:intersection}.

To pass from this kinematic statement to arbitrary coordinated noise, let $Q_r$ denote the Hilbert--Schmidt projection off $\cV_r$. In normalized vectorization, the projected Choi identity is
\begin{equation}\label{eq:Achoi}
Q_r C(\cS-\cS^\sharp)Q_r
=-\sum_\alpha |Q_r\cJ(L_\alpha)\rangle\langle Q_r\cJ(L_\alpha)|,
\qquad \cS^\sharp=\Gamma_\rho\cS^\dagger\Gamma_\rho^{-1}.
\end{equation}
Forward local jumps are killed by $Q_r$. Every left-only or right-only multiplication term has the identity vector on one side and is also killed, including arbitrary coherent terms. Exact symmetry makes the negative-semidefinite sum zero. Each reversed jump therefore lies in $\cV_r$, and~\eqref{eq:intersection} makes every centered jump zero. This is the positive-matrix form of the established KMS noise-closure principle~\cite{FagnolaUmanita,DingLiLin}.

We will also use its noise-span form at the threshold. Project instead only off the identity. Ordinary-trace centering is preserved by reversal because $\Tr\cJ(L)=\overline{\Tr L}$. Hence strict symmetry gives the equality of positive centered-noise matrices
\begin{equation}\label{eq:Anoiseclosure}
\sum_\alpha |L_\alpha\rangle\langle L_\alpha|
=\sum_\alpha |\cJ(L_\alpha)\rangle\langle\cJ(L_\alpha)|.
\end{equation}
Their ranges coincide, so $\operatorname{span}\{L_\alpha\}$ is invariant under $\cJ$. This derivation uses the ordinary-trace centering of the present paper directly; it does not substitute it silently for the Gibbs centering in a special GKLS representation. The support-exclusion projection~\eqref{eq:Achoi} is insensitive to an added Hamiltonian derivation; the later strict-rate arguments do not admit that addition.

\subsection{The cofactor vector couples to every energy mode}
For $a+b=N+1$, the matrix~\eqref{eq:cofactor-matrix} has rank $a-1$ and a one-dimensional kernel. Its signed cofactors give
\begin{equation}
u_j=(-1)^j\det M_{\widehat j}\quad(0\le j<a),\qquad u_j=0\quad(j\ge a).
\end{equation}
Every listed cofactor is nonzero. The empty determinant for $a=1$ is one.

For clarity, the boundary Krylov identity is
\begin{equation}\label{eq:Akrylov}
\operatorname{span}\{e_0,he_0,\ldots,h^{a-1}e_0\}=E_{\{0,\ldots,a-1\}}.
\end{equation}
The Krylov matrix is triangular with nonzero diagonal, because the furthest component of $h^ke_0$ is the product of the first $k$ hoppings. The same recurrence shows that every eigenvector has nonzero first component and that the eigenvalues are simple.

Write $u=p(h)e_0$, $Fu=q_0(h)e_0$, with $\deg p\le a-1$ and $\deg q_0\le b-1$. At every energy node,
$q_0(\epsilon_i)=e^{-s\epsilon_i}p(\epsilon_i)$.
If $p,q_0$ vanished together at one node, divide them by its linear factor. The resulting exponential-polynomial difference would vanish at $N-1$ other nodes, but could have at most $N-2$ distinct real zeros. To see the latter fact, if $\deg p\le A-1$ and $\deg q\le B-1$, then $B$ derivatives of $e^{-sx}p(x)-q(x)$ give $e^{-sx}(D-s)^Bp(x)$. The polynomial operator $(D-s)^B$ is invertible on degree at most $A-1$, so Rolle's theorem bounds the original number of zeros by $A+B-1$. Constant-polynomial endpoints are immediate. Thus $\langle\phi_i,u\rangle\ne0$ for every $i$.

For odd $N$, both supports have length $(N+1)/2$. For even $N=2m$, use $(a,b)=(m,m+1)$; an arbitrary vector in the larger equal-length support intersection need not couple to every mode. This distinction is necessary for primitive attainment.

\subsection{Actual generator, primitivity, and complete spectrum}
For the pair~\eqref{eq:pair},
\begin{equation}
R=\norm v^2\Id+\dg(uu^\dagger-vv^\dagger).
\end{equation}
The reversal exchanges the two jumps. Equations~\eqref{eq:completion}--\eqref{eq:completion-energy} give stationarity and strict symmetry. Here $K=\dg(k)$ up to a scalar. Write $u_E=(\alpha_i)_i$ and $v_E=(f_i\alpha_i)_i$ for the energy-basis coordinates of $u$ and $v$. In those coordinates, the covariance $C_{ij}=\Tr(\sigma c_j^\dagger c_i)$ obeys $\dot C=XC+CX^\dagger+v_Ev_E^\dagger$. The drift $X$ acts on the covariance. The full spin spectrum, including odd operators, follows from the two-parity normal form below.
\begin{equation}\label{eq:AkX}
\begin{split}
k_{ij}&=\frac i2\frac{f_j-f_i}{f_i+f_j}(1-f_if_j)\alpha_i\overline{\alpha_j},\\
X&=-ik-\tfrac12(u_Eu_E^\dagger+v_Ev_E^\dagger),\qquad
X_{ij}=-\frac{f_i(1+f_j^2)}{f_i+f_j}\alpha_i\overline{\alpha_j}.
\end{split}
\end{equation}
With $P_{ii}=\sqrt{f_i/(1+f_i^2)}$, direct multiplication gives $P^{-1}XP=-B$ with $B$ in~\eqref{eq:Cauchy}. Its Cauchy factor is positive definite because
\begin{equation}
\sum_{ij}\overline{z_i}\frac{z_j}{f_i+f_j}
=\int_0^\infty\left|\sum_j z_je^{-f_js}\right|^2ds>0\quad(z\ne0).
\end{equation}
Distinct positive $f_i$ make the exponentials linearly independent. The nonzero overlaps imply $B>0$.

This already proves full-algebra primitivity without treating covariance evolution as the entire problem. Let $\mathcal W=\operatorname{span}\{k^ju_E,k^jv_E:j\ge0\}$. If it were proper, its orthogonal complement would contain a $k$ eigenvector orthogonal to $u_E,v_E$, giving a purely imaginary eigenvalue of $X$ in~\eqref{eq:AkX}, contrary to $P^{-1}XP=-B<0$. Hence $\mathcal W=\C^N$. An observable commuting with $K$, the two jumps, and their adjoints then commutes with every CAR generator. Its commutant is scalar. The faithful-state fixed-algebra criterion, or the stationary commutator identity applied to a fixed observable and its adjoint, makes the fixed space scalar. Strict KMS symmetry excludes nonzero imaginary peripheral eigenvalues and Jordan blocks. Every spin state converges to $\rho$.

The two-parity quasi-free normal form~\cite{BarthelZhang} further gives the full spectrum
\begin{equation}
-\sum_{i=1}^N(m_i+n_i)\lambda_i(B),\qquad m_i,n_i\in\{0,1\}.
\end{equation}
In particular $g=\lambda_{\min}(B)$ and $\Tr B=\nu$. Let
\begin{equation}
s_i=\frac{|\alpha_i|^2(1+f_i^2)}2,\qquad
\zeta_i=s_i\prod_{j\ne i}\tanh^2\!\left(\frac{\beta(\epsilon_i-\epsilon_j)}4\right).
\end{equation}
The Cauchy inverse has $(B^{-1})_{ii}=\zeta_i^{-1}$. Bounding its largest eigenvalue between its largest diagonal entry and its trace gives
\begin{equation}\label{eq:Aexactgap}
\left(\sum_i\zeta_i^{-1}\right)^{-1}\le g\le\min_i\zeta_i.
\end{equation}
Since $\sum_i s_i=\nu$ and every hyperbolic tangent is at most $\tanh(\beta W_1/4)$ in modulus,~\eqref{eq:pair-ceiling} follows.

As a convention check, take $N=3$, hoppings $\sqrt2$, zero fields, $\beta=2\log2$, $u=(5\sqrt2,3,0)^T$, and $v=(5\sqrt2,-3,0)^T$. The canonical completion is
\begin{equation}
K=-9i(c_0^\dagger c_2-c_2^\dagger c_0),\qquad
\nu=59,\qquad \frac g\nu=\frac{25-4\sqrt{34}}{59}.
\end{equation}
The jumps have spin span two and $K$ has span three. Removing $K$ does not give the same stationary construction.

\section{The complete odd-chain sharp-support cone}\label{app:cone}
\setcounter{equation}{0}
We prove Proposition~\ref{prop:cone} for $N=2m+1$, $r=m+1$, and $I_a=[a,a+m]$, $0\le a\le m$. The full-spark and exterior facts from Appendix~\ref{app:support} apply to arbitrary connected Jacobi $h$ at $\beta>0$. Scalars are removed throughout. For an individual even operator, compatibility below means $\cJ(L)\in\cV_r$. The exclusion of interior odd noise additionally uses the positive noise-span identity~\eqref{eq:Anoiseclosure}; it is not a claim about every interior odd kinematic kernel.

\subsection{Even compatibility is exactly quadratic}
Fix a jump supported on an interval of length $s\le r$ whose reversal belongs to $\cV_r$. In a nonzero even output sector choose the minimum occurring index and a nonzero one-index slice as in Appendix~\ref{app:support}. The slice has at most $r$ nonzeros. If $s\le r-1$, full spark requires $N-s+1\ge r+1$, which is impossible.

At $s=r$ the minimum allowed support is exactly $r$. If there are at least two creator slots or two annihilator slots, vary one slot of a repeated species, retain another of the same species, and retain an occurrence of the minimum index. Antisymmetry forces a zero at the retained same-species coordinate, inside the permitted $r$-site window. The slice now has at most $r-1$ nonzeros, again impossible. Thus the only nonconstant even sector is $(1,1)$, so the jump is $Q(M)$ and
\begin{equation}\label{eq:Brev}
\cJ(Q(M))=Q(FM^\dagger F^{-1}).
\end{equation}
In this sector, membership in $\cV_r$ means bandwidth at most $r-1$ for the coefficient matrix, not support inside a single interval.

For a fixed source interval $I_a$, the reversed matrix has columns in $\mathsf X=FE_{I_a}$ and rows in $\mathsf Y^\dagger$, where $\mathsf Y=F^{-1}E_{I_a}$. For each $I_b$, both $\mathsf X\cap E_{I_b}$ and $\mathsf Y\cap E_{I_b}$ are one-dimensional, and their nonzero vectors have no zero coordinate inside $I_b$. Choose such vectors $x_b,y_b$. Then $x_by_b^\dagger$ is banded.

These $r$ rank-one matrices span every banded matrix with those column and row spaces. Indeed, let $t$ be the smallest index of a nonzero row or column. Bandwidth and minimality confine that row or column to $[t,t+r-1]$. Full spark forces exactly $r$ nonzero entries, including its diagonal entry. Both row $t$ and column $t$ are proportional to the selected vectors in that interval. Subtract the rank-one matrix matching the diagonal entry; it clears that row and column simultaneously. Iterate. Different first indices also prove independence. Pulling the matrices back through~\eqref{eq:Brev} gives $r$ compatible directions per source interval.

These source spaces are in direct sum. In a relation among them, the earliest nonzero source interval has an endpoint row and column that no later interval can cancel. Their vanishing would put its matrix in an interval of length $r-1$, already excluded. Induction proves the claim. Explicitly one can choose
\begin{equation}\label{eq:Bvectors}
\begin{split}
b_{ab}&\in E_{I_a}\cap F^{-1}E_{I_b},\qquad
a_{ab}\in E_{I_a}\cap FE_{I_b},\\
M_{ab}&=a_{ab}b_{ab}^\dagger,\qquad
M_{ba}=FM_{ab}^\dagger F^{-1}.
\end{split}
\end{equation}
For a loop take $a_{aa}=Fb_{aa}$, giving $\cJ(Q_{aa})=Q_{aa}$. There are $r^2$ independent ordered even directions.

\subsection{Only boundary odd noise survives positive global closure}
For a left-boundary odd input of span $s\le r$, a nonzero transferred sector must have some physical coefficient touching site $0$. Otherwise all creator labels contain $0$, and wedge multiplication by $e_0$ annihilates the tensor. But $e_0$ is outside the transferred full-spark space, so that wedge map is injective, a contradiction.

Choose a coefficient touching $0$. If a species has at least two slots, vary one while retaining another of that species and retaining the endpoint-support condition. For varying indices beyond $r-1$, physical locality forces zero; at the retained index antisymmetry forces zero. A nonzero full-spark slice would then have at most $r-1$ nonzeros. Hence only degrees $(1,0)$ and $(0,1)$ survive. Their support intersections have dimension $\max(s+r-N,0)$, which is one only when $s=r$. They are exactly the left pair $A_L=c(u_L)$, $B_L=c^\dagger(Fu_L)$.

Reflection gives the right pair~\eqref{eq:right-pair}. The sign follows from $\cJ(\Pi A)=-\Pi\cJ(A)$ for odd $A$. Its total exterior degree in the left convention is $2N-1$, whereas the left pair has degree one.

For interior odd inputs the two-endpoint argument of Appendix~\ref{app:support} says that every nonzero transferred homogeneous component has some coefficient at each physical endpoint. Its degree is between $3$ and $2N-3$. At such a degree, every component of the \emph{forward} noise span comes only from proper-interior intervals and is identity at both endpoints in the support sense. By~\eqref{eq:Anoiseclosure}, the positive KMS noise span must be invariant under $\cJ$~\cite{FagnolaUmanita}. Total exterior degree is preserved by $\cJ$, so projecting the full span onto the chosen degree preserves this invariance even when the individual jumps mix parity or degree. Reversing an interior component would belong to that same projected span but necessarily have an endpoint coefficient, a contradiction. This uses global noise-space invariance, not an unproved classification of every possible interior odd kinematic kernel.

\subsection{Positive coefficients and parity mixing}
The full independent coordinate basis consists of $Q_{ab}$ and the four odd boundary directions. Denote these basis operators by $B_\mu$ and write $L_\alpha=\sum_\mu\ell_{\alpha\mu}B_\mu$. The coefficient Gram matrix is
\begin{equation}\label{eq:Bgram}
C_{\mu\nu}=\sum_\alpha\ell_{\alpha\mu}\overline{\ell_{\alpha\nu}},\qquad C\ge0.
\end{equation}
This is a coordinate matrix for the positive centered-noise operator, not a claim that the $B_\mu$ are orthonormal. If $G_{\mu\nu}=2^{-N}\Tr(B_\mu^\dagger B_\nu)$, its physical strength is $\nu=\Tr(CG)$. Independence makes $C$ unique. Each individual interval-supported jump has coefficients in only its source block. Thus its positive noise Gram matrix has correlations only within a common source interval. Reversal swaps the two labels of $Q_{ab}$ and is antilinear. Thus in these coordinates~\eqref{eq:Anoiseclosure} reads $C=U\overline C U^T$, where $U$ represents the label swap (and the corresponding boundary reversal). A correlation between $Q_{ab}$ and $Q_{ac}$ with $b\ne c$ would reverse to a correlation between distinct source blocks, which is forbidden. Only the diagonal coefficients remain, with equal nonnegative weights for $Q_{ab}$ and $Q_{ba}$.

At boundary $\eta\in\{L,R\}$, set $a_L=0$, $a_R=m$ and use the fixed coordinates
\begin{equation}
X_\eta=(A_\eta+B_\eta)/\sqrt2,\qquad
Y_\eta=i(A_\eta-B_\eta)/\sqrt2,\qquad Z_\eta=Q_{a_\eta a_\eta}.
\end{equation}
They are fixed by the antilinear $\cJ$; no Hilbert--Schmidt orthonormality is presumed. The odd directions at $\eta$ can correlate only with the loop $Q_{a_\eta a_\eta}$. KMS invariance then says each boundary Gram block is both Hermitian positive semidefinite and real, hence in $\mathbb S_+^3(\R)$. There are $r(r+1)/2-2$ remaining scalar loop/pair weights. Conversely every such choice admits an interval-supported factorization, is reversed, and has the completion~\eqref{eq:completion}. This proves~\eqref{eq:cone}.

Even-only members conserve $\widehat N=\dg(I)$ and are not primitive. Adding any positive amount of either primitive boundary pair makes the common Dirichlet kernel scalar, but supplies no quantitative lower gap.

For $U_\theta=e^{i\theta\widehat N}$, write $\mathcal U_\theta(A)=U_\theta A U_\theta^\dagger$. Number averaging acts on generators as
\begin{equation}
\overline{\cS}=\frac1{2\pi}\int_0^{2\pi}\mathcal U_\theta\cS\mathcal U_\theta^{-1}\,d\theta.
\end{equation}
Number rotations commute with $H,\rho$ and preserve every physical interval and $\nu$. The variational gap~\eqref{eq:gap} is concave in the generator. Number averaging therefore cannot reduce it, while eliminating odd/even correlations and making the odd $2\times2$ part of each boundary block proportional to the identity. This is an averaging argument about admissible generators, not a restriction on physical states. Write the averaged generator as $\overline{\cS}=\sum_j\cS_j$, where each nonzero component is an even loop/pair or one of the two boundary pairs. Let $\nu_j>0$ be the actual strength of $\cS_j$, including both members of a reversed pair. Then $\sum_j\nu_j=\nu$ and
\begin{equation}
\frac{\overline{\cS}}{\nu}=\sum_j\frac{\nu_j}{\nu}\frac{\cS_j}{\nu_j}.
\end{equation}
Thus the strength-one averaged generator is a convex combination of the $r(r+1)/2+2$ normalized components. Every such convex combination is already admissible, proving equality of the fixed-strength optimization problems. The full spectral constraint remains of dimension $4^N$.

\subsection{Charge injection}
For $X=\widehat N-\Tr(\rho\widehat N)\Id$, commutation with $\rho$ makes its KMS and stationary forms coincide. Even rays commute with $X$. For one reversed boundary pair, writing $f_j=e^{-\beta\epsilon_j/2}$ in the energy basis,
\begin{equation}
\nu_{\rm pair}=\tfrac12\sum_j|u_j|^2(1+f_j^2),\qquad
\cE_{\rm pair}(X)=\sum_j|u_j|^2\frac{f_j^2}{1+f_j^2}.
\end{equation}
Their ratio is a convex average of $2f_j^2/(1+f_j^2)^2\le1/2$. The right parity twist does not affect these expressions. Since $\norm X_{\KMS}^2=\chi_\beta$, summing the two pairs proves~\eqref{eq:charge-ceiling} for the averaged cone and therefore for the original generator. Twirling preserves $\nu_{\rm odd}$ and cannot decrease its gap. A primitive member necessarily has $\nu_{\rm odd}>0$; an arbitrarily strong conserving component alone cannot overcome this fixed injection bound.

\section{Factorial localization of compatible vectors}\label{app:localization}
\setcounter{equation}{0}
This appendix establishes~\eqref{eq:factorial}--\eqref{eq:mu}. A constant onsite field rescales $F$ and does not change a compatible direction, so take $h=JA_N$. Write $N=2m+1$, $r=m+1$, $I_a=\{a,\ldots,a+m\}$, and $T=e^{\tau A_N}$. The checkerboard matrix $S=\diag((-1)^j)_{j=0}^{N-1}$ satisfies $F=STS$ and removes the signs in the relevant cofactor ratios. For the positive compatible vector $v=v_{ab}$, put $p=a+b$, $R=I_b^c$, and $C_j=I_a\setminus\{j\}$. Strict total positivity gives
\begin{equation}\label{eq:Cratio}
\frac{v(j)}{v(p)}=\frac{\det T[R,C_j]}{\det T[R,C_p]}\qquad(j\in I_a).
\end{equation}
Outside $I_a$, the numerator is zero by definition of $v$. It remains to bound a ratio of positive minors, rather than an individual heat-kernel entry.

\subsection{Exclusion paths in a finite Young rectangle}
An ordered $m$-particle configuration $x_0<\cdots<x_{m-1}$ on $\{0,\ldots,2m\}$ corresponds to a partition
\begin{equation}
\lambda_i=x_{m-i}-(m-i),\qquad i=1,\ldots,m,
\end{equation}
inside the rectangle $m\times(m+1)$. In the exterior power of the path adjacency matrix, an allowed hop changes one coordinate by one, has weight one, and does not exchange particle order. It is therefore the addition or removal of one box. Thus, if $A^{[m]}$ is this additive exterior-power matrix, $\det T[R,C]=\langle R,e^{\tau A^{[m]}}C\rangle$. The minors are weighted sums of walks in the finite Young rectangle; the factor $\tau^n/n!$ counts a walk with $n$ hops. This is the precise connection between the support kernel and the tableau calculation below.

We use Stanley's classical relation $DU-UD=I$ on Young's lattice~\cite[Theorem 2.2]{Stanley}, where $U$ adds and $D$ removes a box. At the level of formal power series,
\begin{equation}\label{eq:Cnormal}
e^{\tau(U+D)}=e^{\tau^2/2}e^{\tau U}e^{\tau D}.
\end{equation}
All walk coefficients are nonnegative. Consequently the unrestricted Young-lattice kernel bounds the finite-rectangle kernel from above, coefficient by coefficient. We need no assertion about an unbounded-operator exponential on a Hilbert space. If
$P(\lambda/\mu)=f^{\lambda/\mu}/|\lambda/\mu|!$, where $f^{\lambda/\mu}$ counts standard tableaux, the unrestricted kernel is
\begin{equation}\label{eq:Ckernel}
\langle\lambda,e^{\tau(U+D)}\gamma\rangle
=e^{\tau^2/2}\sum_{\mu\subseteq\lambda\cap\gamma}
\tau^{|\lambda|+|\gamma|-2|\mu|}P(\lambda/\mu)P(\gamma/\mu).
\end{equation}
Equivalently, $P$ is the probability that independent continuous labels on the boxes obey all row and column order constraints. This interpretation permits upper bounds by dropping cross-piece constraints; it does not assume that arbitrary skew pieces are independent.

Put $q_0=m-b$, $c_0=m-a$, and $D_0=ab+c_0q_0$. The partitions of $R$ and $C_p$ are
\begin{equation}
\lambda_R=((m+1)^{q_0}),\qquad
\lambda_{C_p}=((a+1)^{q_0},a^b),\qquad
\omega=((a+1)^{q_0}).
\end{equation}
An exponent denotes repeated rows. Let $A_-=P(a^b)$ and $A_+=P(c_0^{q_0})$, with empty shapes assigned probability one. Shortest paths from $C_p$ to $R$ remove the lower-left $a\times b$ rectangle and add the upper-right $c_0\times q_0$ rectangle. These operations are incomparable; all their interleavings remain in the finite rectangle. Counting just these paths gives
\begin{equation}\label{eq:Cdenom}
\det T[R,C_p]\ge A_-A_+\tau^{D_0}.
\end{equation}

\subsection{A displaced cofactor and the tableau sum}
For $j=p+k$, $0\le k\le q_0$,
\begin{equation}
\lambda_{C_j}=((a+1)^{q_0-k},a^{b+k}),\qquad
\omega_j=\lambda_R\cap\lambda_{C_j}=((a+1)^{q_0-k},a^k).
\end{equation}
Given $\mu\subseteq\omega_j$, write $\ell=|\omega_j|-|\mu|$. Rotation of $\omega/\mu$ gives a straight partition $\kappa$ of size $k+\ell$ containing the column $\eta=(1^k)$. Dropping the constraints between this part and the two rectangles gives
\begin{equation}\label{eq:Cpieces}
P(\lambda_R/\mu)\le A_+\frac{f^\kappa}{(k+\ell)!},\qquad
P(\lambda_{C_j}/\mu)\le A_-\frac{f^{\kappa/\eta}}{\ell!}.
\end{equation}
The differential-poset identity also yields
\begin{equation}\label{eq:Ctableaux}
\sum_{\kappa\vdash k+\ell} f^\kappa f^{\kappa/\eta}
=\frac{(k+\ell)!}{k!}.
\end{equation}
For completeness, $D U^n=U^nD+nU^{n-1}$ follows from $DU-UD=I$. Iterating and taking the coefficient between the empty partition and $\eta$ proves~\eqref{eq:Ctableaux}, since a column has one standard tableau. Extending the sum over admissible $\mu$ to all such $\kappa$ only increases it. Equations~\eqref{eq:Ckernel} and~\eqref{eq:Cpieces} therefore give
\begin{equation}
\det T[R,C_j]
\le A_-A_+\tau^{D_0}\,e^{\tau^2/2}
\sum_{\ell\ge0}\frac{\tau^{k+2\ell}}{k!\ell!}
=A_-A_+\tau^{D_0}e^{3\tau^2/2}\frac{\tau^k}{k!}.
\end{equation}
Divide by~\eqref{eq:Cdenom}. The map $\mu\mapsto\kappa$ is injective because it is the rotated complement in the fixed rectangle $\omega$. Extending to all $\kappa$ therefore introduces only additional nonnegative summands. Reflection sends $(a,b,j)$ to $(m-a,m-b,2m-j)$ and proves the other side of~\eqref{eq:factorial}. Since $v$ is a unit vector, $|v(p)|\le1$, and
\begin{equation}
\sum_j(j-p)^2|v(j)|^2
\le2e^{3\tau^2}\sum_{k\ge1}\frac{k^2\tau^{2k}}{(k!)^2}
=2\tau^2e^{3\tau^2}I_0(2\tau).
\end{equation}
The reversed direction interchanges $a,b$ and has the same center. The boundary linear pair is the endpoint instance. Uniform hopping is used in the unit-weight Young-graph representation; this argument does not supply a uniform-disorder extension.

\section{The actual KMS form and the cubic ceiling}\label{app:forms}
\setcounter{equation}{0}
\subsection{Explicit finite-size constants}
Throughout this appendix $L=N-1\ge2$, $\tau=\beta J/2$, and $z=\beta(|\epsilon_0|+2J)$. The localization moment $\mu=\mu(\tau)$ is given in~\eqref{eq:mu}. Define
\begin{align}
V_0&=\frac{L-L^{-3}}{120\cosh^2(z/2)},\qquad
 e_0=\frac{8\mu(\tau)}{L^2},\label{eq:constants1}\\
d_0^2&=\frac{[\cosh(4\tau)-1]^2(L-1)(L+2)}{128L^4},\label{eq:constants2}\\
b_N&=\frac{[\sqrt{8d_0^2}+\sqrt{8d_0^2+4e_0}]^2}{4V_0}.\label{eq:bN}
\end{align}
The roles of these constants are distinct: $V_0$ bounds the KMS variance from below, $e_0$ bounds stationary energy per unit strength, and $d_0$ bounds the difference between the two test vectors needed to convert the stationary form to the KMS form. None depends on the allocation of noise within the admissible cone.

Let $X(B)=\dg(B)-\Tr[\rho\dg(B)]\Id$ for Hermitian one-particle $B$. The matrices $B$ in this appendix are not physical jump operators. We retain both the stationary form and the KMS form,
\begin{equation}\label{eq:Dforms}
\cE_s(X)=-\operatorname{Re}\Tr[\rho X\cG(X)],\qquad
\cE_{\KMS}(X)=-\ip{X}{\cG(X)}.
\end{equation}
For Hermitian $X$ and a stationary state, the Lindblad product identity gives
\begin{equation}\label{eq:Dcomm}
\cE_s(X)=\frac12\sum_\alpha\Tr\rho[L_\alpha,X]^\dagger[L_\alpha,X].
\end{equation}
The Hamiltonian term drops out only after stationarity is used in this identity. This is not permission to omit the canonical correction in the generator.

\subsection{Energy of a slowly varying profile}
Number averaging preserves the forms of every number-conserving test, as well as $\nu$, so first use the ray decomposition of Appendix~\ref{app:cone}. In the uniform-chain gauge a conserving ray has coefficient matrix $M=\sigma Svv^\dagger$, with $\norm v=1$. Its centered jump strength is $\nu_M=\norm M_F^2/4$. If $D=\diag f$ and $p$ is its localization center, then
\begin{equation}\label{eq:Dcommbound}
\norm{[D,M]}_1\le2\norm M_F\norm{(D-f_pI)v}
\le2\norm M_F\sqrt{\mu}\,\ell,
\qquad \ell=\max_j|f_{j+1}-f_j|.
\end{equation}
Here $\norm{\cdot}_1$ on a one-particle matrix is its trace norm. A singular-value decomposition gives $\norm{\dg(T)}_{\rm op}\le\norm T_1$, without any normality assumption on $T$. Boundary linear rays obey the corresponding estimate with their endpoint-centered moment. The right-boundary parity factor commutes with $X(D)$. For the parabolic profile, $\ell\le1/L$ and $f_0=f_L=0$, so
\begin{equation}\label{eq:Dstationary}
\cE_s(X_f)\le\frac{8\nu\mu}{L^2}=\nu e_0.
\end{equation}
The linear contribution actually needs only the smaller coefficient one; eight bounds the complete cone.

\subsection{Variance and the coefficient-space correction}
The finite-Fock Wick calculation in the actual Gibbs metric gives
\begin{equation}\label{eq:Dwick}
\ip{X(B)}{X(C)}=\Tr(WBWC),\qquad
W=(e^{\beta h/2}+e^{-\beta h/2})^{-1}.
\end{equation}
In particular, $W\ge[2\cosh(z/2)]^{-1}I$, $W\le I/2$, and
\begin{equation}
\norm{X_f}_{\KMS}^2\ge\frac{\sum_j f_j^2}{4\cosh^2(z/2)}
=\frac{L-L^{-3}}{120\cosh^2(z/2)}=V_0.
\end{equation}
One can see the matrix lower bound by vectorizing $B$, or by diagonalizing $W$; it does not require $W$ and $D$ to commute.

On the full real Hermitian coefficient space set
\begin{equation}\label{eq:Dcosh}
\mathcal C=\cosh[(\beta/2)\ad_h],\qquad
D_{\rm corr}=(\mathcal C-I)D,\qquad Y=X(D_{\rm corr}).
\end{equation}
For Hermitian many-body operators $X,Z$, direct cyclicity of the trace gives
\begin{equation}\label{eq:Dmodularsym}
\operatorname{Re}\Tr(\rho XZ)
=\operatorname{Re}\ip{\mathcal C_\rho X}{Z},\qquad
\mathcal C_\rho X=\tfrac12\bigl(\rho^{1/2}X\rho^{-1/2}+\rho^{-1/2}X\rho^{1/2}\bigr).
\end{equation}
On centered quadratic tests, conjugation by the half Gibbs density gives $\mathcal C_\rho X(B)=X(\mathcal C B)$. Indeed the two coefficient conjugations are $B\mapsto FBF^{-1}$ and $B\mapsto F^{-1}BF$; their average is the literal multiplier in~\eqref{eq:Dcosh}. Gibbs centering is preserved by both conjugations. Apply~\eqref{eq:Dmodularsym} with $Z=-\cG(X_f)$ to obtain the restricted-form identity

\begin{equation}\label{eq:Dcross}
\cE_s(X_f)=k+\operatorname{Re}\ip{Y}{A X_f},\qquad
k=\cE_{\KMS}(X_f),\quad A=-\cG.
\end{equation}
It is an identity of forms on tests; no invariance of their span under $\cG$ is asserted. The multiplier has $\beta/2$, not the $\beta/4$ entering the canonical coherent correction.

The double commutator is elementary on the path:
\begin{equation}\label{eq:Ddouble}
\norm{[h,[h,D]]}_F^2=\frac{8J^4(L-1)(L+2)}{L^4}.
\end{equation}
Its endpoint diagonal entries are $-2J^2(L-1)/L^2$, its interior diagonal entries are $4J^2/L^2$, and its second off-diagonal entries are $-2J^2/L^2$. Since $\norm{\ad_h}_{F\to F}\le4J$, the even power series gives
\begin{equation}
\norm{D_{\rm corr}}_F^2\le
\frac{[\cosh(2\beta J)-1]^2(L-1)(L+2)}{32L^4},
\qquad \norm Y_{\KMS}^2\le\frac14\norm{D_{\rm corr}}_F^2\le d_0^2.
\end{equation}
The scalar onsite shift cancels from $\ad_h$ but is retained in the variance bound.

\subsection{A parent norm without a many-body condition number}
For the number-averaged cone, the positive KMS parent has operator norm at most $8\nu$. To check this, work in Hilbert--Schmidt coordinates and diagonalize $q$. With $R=\sum L_\alpha^\dagger L_\alpha$, the parent is
\begin{equation}\label{eq:Dparent}
Z\longmapsto D_cZ+ZD_c-\sum_\alpha V_\alpha ZV_\alpha^\dagger,
\quad (D_c)_{ij}=\frac{\sqrt{q_iq_j}}{q_i+q_j}R_{ij},
\quad V_\alpha=q^{-1/2}L_\alpha q^{1/2}.
\end{equation}
The Schur multiplier in $D_c$ is completely positive: its kernel is
$\int_0^\infty\sqrt{q_iq_j}e^{-t(q_i+q_j)}dt$. It takes the identity to $\Id/2$, hence $\norm{D_c}\le\norm R/2$.
For a centered rank-one quadratic jump, $\norm{Q(M)}_{\rm op}\le\norm M_F$. One can verify this directly by writing $M=\sigma uv^\dagger$ with unit $u,v$ and reducing to their two-mode CAR algebra. If $t=|u^\dagger v|$, the nontrivial centered block has largest singular value $|\sigma|(1+\sqrt{1-t^2})/2\le|\sigma|$, and its remaining scalar blocks have modulus $|\sigma|t/2$.

For a modular pair $M,M'=FM^\dagger F^{-1}$, write $\widetilde M=F^{-1/2}MF^{1/2}$. The midpoint transform of $M'$ is $\widetilde M^\dagger$. In an energy basis, an entry $M_{ij}$ contributes $|M_{ij}|^2[1+(f_j/f_i)^2]$ to the original pair and $2|M_{ij}|^2f_j/f_i$ to the midpoint pair. Therefore
\begin{equation}\label{eq:Dmidpoint}
\sum_{\text{pair}}\norm{\widetilde M}_F^2\le\sum_{\text{pair}}\norm M_F^2.
\end{equation}
Trace centering is preserved by similarity. Since $\sum\norm M_F^2=4\nu_Q$, the two drift terms together have norm at most $4\nu_Q$, and the recycling sum also has norm at most $4\nu_Q$. This gives $8\nu_Q$ for conserving rays. The corresponding coefficient-vector argument gives $4\nu_{\rm odd}$ for linear rays; a right-boundary parity twist commutes with $q$ and changes neither norm. Summation proves the asserted uniform bound. This use of complete positivity concerns the drift Schur multiplier, not the filter used in Appendix~\ref{app:modes}.

Positivity then gives $\norm{AX_f}_{\KMS}^2\le8\nu k$. Taking absolute values in~\eqref{eq:Dcross} yields
\begin{equation}
k\le\nu e_0+\sqrt{8\nu d_0^2 k}.
\end{equation}
For $\nu>0$, solving this quadratic inequality for $\sqrt{k/\nu}$ and dividing by $V_0$ gives~\eqref{eq:bN}. If $\nu=0$, the centered noise and its canonical completion vanish, so $k=0$ directly. Number averaging preserves the original $X_f$ energy and variance, so the conclusion applies before averaging, including parity-mixed noise. It is unnecessary to assert the same parent-norm bound before averaging.

For $\nu>0$, the simpler estimate is $k/\nu\le2e_0+8d_0^2$. At $L\ge2$,
\begin{equation}
\frac1{1-L^{-4}}\le\frac{16}{15},\qquad
\frac{(L-1)(L+2)}{L^2(1-L^{-4})}\le\frac65.
\end{equation}
Substitution gives $b_N\le C(\tau,z)L^{-3}$. This proves the energy bound and the gap ceiling. For a primitive strict-KMS generator a nonconstant Hermitian eigenobservable with decay $g$ supplies, by a maximizing input state and trace duality, a trace-error lower bound $e^{-gs}$. Thus $\tmix(\varepsilon)\ge g^{-1}\log(1/\varepsilon)\ge(\nu b_N)^{-1}\log(1/\varepsilon)$ for $0<\varepsilon<1$.

\section{A dimension-independent profile estimate and a band of slow modes}\label{app:modes}
\setcounter{equation}{0}
We prove~\eqref{eq:Lipschitz} and~\eqref{eq:band} without replacing the full KMS metric by a Euclidean profile metric. Define
\begin{align}
a_\tau&=\sqrt5\,[2\tau\sinh(5\tau)+(\tau^2/2)\cosh(5\tau)],\nonumber\\
b_\tau&=\sqrt5\,(\tau^2/2)\sinh^2(5\tau),\label{eq:Eab}\\
K(\tau)&=8\mu+16\sqrt\mu(a_\tau+b_\tau)
+16a_\tau^2+48a_\tau b_\tau+48b_\tau^2.\label{eq:EK}
\end{align}
These constants need not improve the single-profile constant in Appendix~\ref{app:forms}.

\subsection{An integral of the stationary form}
On the real vector space of Hermitian coefficient matrices, use a Frobenius-orthonormal basis and represent the two symmetric real bilinear forms by $Q_s,Q_{\KMS}$. In these coordinates $\mathcal C$ is self-adjoint and has eigenvalues $\cosh[\beta(\epsilon_i-\epsilon_j)/2]\ge1$. Polarizing~\eqref{eq:Dmodularsym} gives the restricted-form identity
\begin{equation}\label{eq:Eform}
Q_s=\tfrac12(\mathcal C Q_{\KMS}+Q_{\KMS}\mathcal C),\qquad
\mathcal C=\cosh[(\beta/2)\ad_h]\ge I.
\end{equation}
Integrating the derivative of $e^{-u\mathcal C}Q_{\KMS}e^{-u\mathcal C}$ gives
\begin{equation}\label{eq:Eintegral}
\cE_{\KMS}(X(B))=2\int_0^\infty
\cE_s\bigl(X(e^{-u\mathcal C}B)\bigr)\,du.
\end{equation}
The exponential acts on coefficients, not on physical states. The equation must be solved on the full coefficient space before taking diagonal tests.

Appendix~\ref{app:forms} gives, for an endpoint-zero profile of Lipschitz constant $\ell$,
\begin{equation}\label{eq:Estationary}
\cE_s(X(D))\le8\nu\mu\ell^2,
\qquad \cE_s(X(B))\le8\nu\norm B_{\rm op}^2.
\end{equation}
For the second estimate use $\norm{[M,B]}_1\le2\norm M_F\norm B_{\rm op}$ for rank-one $M$; the boundary linear estimate is smaller. We only need real symmetric $B$ in the positive-hopping gauge.

\subsection{Fourier control of the coefficient filter}
The spectrum of $A_N$ lies in $[-2,2]$. Choose a Lipschitz cutoff $\psi$ equal to one on $[-4,4]$, linear to zero on $4<|x|<5$, and zero elsewhere. For $u\ge0$ let
\begin{equation}
\phi_u(x)=\psi(x)\frac{e^{-u\cosh(\tau x)}-e^{-u}}x,
\qquad\phi_u(0)=0.
\end{equation}
With $\widehat\phi(s)=\int e^{-isx}\phi(x)dx$, Cauchy--Schwarz and Plancherel imply
\begin{equation}
\frac{\norm{\widehat\phi}_1}{2\pi}
\le\frac{(\norm\phi_2^2+\norm{\phi'}_2^2)^{1/2}}{\sqrt2}.
\end{equation}
On $[-5,5]$, the quotient and its derivative are bounded respectively by
\begin{equation}
e^{-u}u\tau\sinh(5\tau),\qquad
\tfrac12e^{-u}\tau^2[u\cosh(5\tau)+u^2\sinh^2(5\tau)].
\end{equation}
Use the length-ten support and $|\psi'|\le1$ to obtain
\begin{equation}\label{eq:Efourier}
\frac{\norm{\widehat{\phi_u}}_1}{2\pi}
\le e^{-u}(a_\tau u+b_\tau u^2).
\end{equation}
Conjugation functional calculus gives
\begin{equation}
\phi_u(\ad_{A_N})(T)=\frac1{2\pi}\int\widehat{\phi_u}(s)
 e^{isA_N}T e^{-isA_N}\,ds.
\end{equation}
Every energy difference lies in the region where $\psi=1$, so
\begin{equation}\label{eq:Efilter}
(e^{-u\mathcal C}-e^{-u})D=\phi_u(\ad_{A_N})[A_N,D],\qquad
\norm{(e^{-u\mathcal C}-e^{-u})D}_{\rm op}
\le2\ell e^{-u}(a_\tau u+b_\tau u^2).
\end{equation}
This estimate has no factor depending on matrix size. In particular, it makes no false claim that $e^{-u\mathcal C}$ is completely positive.

The square root of a positive stationary form is a seminorm. Equations~\eqref{eq:Estationary}--\eqref{eq:Efilter} give
\begin{equation}
\sqrt{\cE_s(X(e^{-u\mathcal C}D))}
\le\sqrt{8\nu}\ell e^{-u}
[\sqrt\mu+2a_\tau u+2b_\tau u^2].
\end{equation}
Insert this in~\eqref{eq:Eintegral}. The integral of the square, multiplied by $16$, is precisely~\eqref{eq:EK}. All filtered matrices remain real symmetric; number averaging preserves their forms. This proves~\eqref{eq:Lipschitz} for the original generator.

\subsection{Min--max with the true Gram matrix}
Take the Euclidean-orthonormal profiles
\begin{equation}
f_q(j)=\sqrt{2/L}\sin(\pi qj/L),\qquad q=1,\ldots,L-1.
\end{equation}
Their endpoints vanish and $\ell_q^2\le2\pi^2q^2/L^3$. The Wick lower bound therefore gives individual Rayleigh quotients at most $\mathcal A\nu q^2/L^3$. The associated observables need not be KMS-orthogonal.

For a primitive generator, restrict the full KMS parent to the span of $X(f_1),\ldots,X(f_d)$. Let $V_d,Q_d$ be its Gram and energy matrices. They obey
\begin{equation}
V_d\ge[4\cosh^2(z/2)]^{-1}I,\quad Q_d\ge0,\quad
\Tr(V_d^{-1}Q_d)\le\frac{\mathcal A\nu}{L^3}\sum_{q=1}^d q^2.
\end{equation}
If $\eta_1\le\cdots\le\eta_d$ are their generalized eigenvalues, full-space min--max gives $\lambda_k\le\eta_k$, and positivity gives $(d-k+1)\eta_k\le\sum_j\eta_j$. With $d=\min(2k,L-1)$,
\begin{equation}
\frac{\lambda_k}{\nu}\le\frac{\mathcal A}{L^3}
\frac{d(d+1)(2d+1)}{6(d-k+1)}
\le\frac{8\mathcal A}{3}\frac{k^2}{L^3},\qquad1\le k\le m.
\end{equation}
This counts full-spin eigenvalues with multiplicity. It neither makes the trial functions eigenvectors nor assumes a closed density evolution.

\section{Scheduled dynamics and a common physical witness}\label{app:schedules}
\setcounter{equation}{0}
All parents in this appendix use one fixed $h,\beta,\rho$. Let $\mathcal I_\rho(X)=\rho^{1/4}X\rho^{1/4}$, an isometry from the KMS operator space to Hilbert--Schmidt space. For an instantaneous Heisenberg generator put
\begin{equation}
A_s=-\mathcal I_\rho\cG_s\mathcal I_\rho^{-1}\ge0.
\end{equation}
Strict symmetry makes the forward-state propagator in these coordinates
$U=\Gamma_\rho^{-1/2}\Phi\Gamma_\rho^{1/2}$ satisfy $\dot U=-A_sU$, in chronological order. The stationary unit vector is $\rho^{1/2}$.

\subsection{A signed overlap, not a gap bound for products}
Use the fixed unit vector $x=\mathcal I_\rho(X_f)/\norm{X_f}_{\KMS}$, orthogonal to $\rho^{1/2}$. Theorem~\ref{thm:cubic} gives $\langle x,A_sx\rangle\le b_N\nu(s)$. Let $u_s=U(s)x$ and
\begin{equation}
a=\frac12\int\langle x,A_sx\rangle ds\le\frac{b_N\mathcal B}{2},\qquad
z_0=\langle x,Ux\rangle.
\end{equation}
Differentiating $\norm{u_s}^2$ gives the energy identity below. For the overlap, write
\begin{equation}
1-\langle x,Ux\rangle=\int\langle A_s^{1/2}x,A_s^{1/2}u_s\rangle\,ds.
\end{equation}
Cauchy--Schwarz first in the Hilbert space and then in time gives
\begin{equation}\label{eq:Fenergy}
\int\langle u_s,A_su_s\rangle ds=\frac{1-\norm{Ux}^2}{2},\qquad
|1-z_0|\le\sqrt{a(1-\norm{Ux}^2)}.
\end{equation}
Since $|z_0|\le\norm{Ux}$, this implies
$|1-z_0|^2\le a(1-|z_0|^2)$. Completing the square places $z_0$ in the disk with center $1/(1+a)$ and radius $a/(1+a)$. In particular,
\begin{equation}\label{eq:Foverlap}
\operatorname{Re}\langle x,Ux\rangle\ge\frac{1-a}{1+a}.
\end{equation}
The signed estimate is useful even when its right side is negative. For a random state-independent schedule, average~\eqref{eq:Foverlap} first. The function $(1-a)/(1+a)$ is convex and decreasing for $a\ge0$, so the same bound holds with expected budget. Only after averaging do we take its positive part. An average of operator-norm lower bounds would not justify this conclusion.

\subsection{Conversion to arbitrary-input trace error}
We include the conversion to keep the normalization explicit; it is an instance of the established contraction comparisons in Refs.~\cite[Theorem 14]{TemmeEtAl} and~\cite[Theorem 4.4]{HiaiRuskai}. For any $\rho$-preserving channel $\Phi$, its central reverse
\begin{equation}
\mathcal R=\Gamma_\rho\Phi^\dagger\Gamma_\rho^{-1}
\end{equation}
is completely positive and trace preserving. In the coordinates above, $\mathcal R\Phi$ is similar to $U^\dagger U$. On the complement of the stationary vector, a top singular vector may be chosen in the real space of Hermitian coordinates. Its inverse transform gives a traceless Hermitian eigenmatrix of $\mathcal R\Phi$ with eigenvalue $s_*^2$, where $s_*=\norm{U-P}$ and $P$ is stationary projection. Trace contractivity of $\mathcal R$ implies
\begin{equation}\label{eq:Fcontract}
s_*^2\le\eta_{\rm tr}(\Phi),\qquad
\eta_{\rm tr}(\Phi)=\sup_{B=B^\dagger,\Tr B=0,\,B\ne0}
\frac{\norm{\Phi(B)}_1}{\norm B_1}.
\end{equation}
The positive and negative parts of $B$ have equal trace. Writing their normalized versions as two states and subtracting $\rho$ from each image gives $\eta_{\rm tr}(\Phi)\le e(\Phi)$. Thus
\begin{equation}
e(\Phi)\ge\norm{U-P}^2
\ge\cplus{\operatorname{Re}\langle x,Ux\rangle}^2.
\end{equation}
Together with~\eqref{eq:Foverlap}, this proves~\eqref{eq:schedule-error}; solving for $\mathcal B$ proves~\eqref{eq:schedule-budget}. This argument works for the averaged channel as well. It does not make a product of strict-KMS channels itself strict-KMS.

\subsection{Concentration in the actual Gibbs state}
For the separate common-state assertion, the constants are
\begin{align}
v_*&=\frac1{4\cosh^2(z/2)},\qquad
R_*=\sqrt{\tfrac12\log(64/v_*)},\nonumber\\
M_*&=R_*+\sqrt{v_*}/8,\qquad
c_*=\frac{31v_*}{64M_*^2}.\label{eq:warmconstants}
\end{align}
They depend on the fixed thermal parameters, not on chain length or schedule. Normalize the parabolic profile so that $\sum f_j^2=1$, retaining $f_j\ge0$, and set $D=\diag f$, $X=X(D)$. Set $V=\norm X_{\KMS}^2\ge v_*$. Klich's finite-Fock trace formula~\cite{Klich} gives
\begin{equation}\label{eq:Fdet}
\Tr\rho e^{s\dg(D)}
=\det[I+K_1(e^{sD}-I)],\qquad
K_1=e^{-\beta h}(I+e^{-\beta h})^{-1}.
\end{equation}
For $s\ge0$, cyclicity of the determinant changes its matrix to
$I+T_sK_1T_s>0$, with $T_s=\sqrt{e^{sD}-I}$. For $s<0$ it becomes $I-T_sK_1T_s>0$, with $T_s=\sqrt{I-e^{sD}}$. Hadamard's determinant inequality therefore gives, in both cases,
\begin{equation}
\Tr\rho e^{s\dg(D)}\le
\prod_j[1+p_j(e^{sf_j}-1)],\qquad p_j=(K_1)_{jj}.
\end{equation}
After subtracting the common mean, each Bernoulli logarithm has second derivative at most $f_j^2/4$. Hence
\begin{equation}\label{eq:Fconcentration}
\Tr\rho e^{sX}\le e^{s^2/8},\qquad
\Pr_\rho(|X|\ge u)\le2e^{-2u^2}.
\end{equation}
This uses the nonnegative profile and a positive determinant representation. No factorization of the Gibbs state in the site basis is assumed.

\subsection{Clipping gives a uniformly bounded state and readout}
For $R>0$, define $\clip_R(t)=\max\{-R,\min\{t,R\}\}$ and use spectral functional calculus. Write $X_R=\clip_R(X)$ and $Y_R=X_R-\Tr(\rho X_R)\Id$. Integration of the tail gives
\begin{equation}\label{eq:Fclip}
\norm{X-Y_R}_{\KMS}^2\le\Tr\rho(X-X_R)^2\le e^{-2R^2},
\qquad \norm{Y_R}_{\rm op}\le R+e^{-R^2}.
\end{equation}
For the first inequality, centering can only reduce the KMS norm, and for Hermitian $T$, $\norm T_{\KMS}^2\le\Tr\rho T^2$. These facts do not require $T$ to commute with $\rho$. Choose $R=R_*$ from~\eqref{eq:warmconstants} and put $Y=Y_{R_*}$. Then
\begin{equation}
\delta:=\norm{X-Y}_{\KMS}/\sqrt V\le1/8,
\qquad \norm Y_{\rm op}\le M_*.
\end{equation}
It follows directly that~\eqref{eq:warmstate} is a normalized state between zero and $2\rho$.

Put $x=\mathcal I_\rho(X)/\sqrt V$ and $y=\mathcal I_\rho(Y)/\sqrt V$. The weaker consequence of~\eqref{eq:Fenergy}, $\operatorname{Re}\langle x,Ux\rangle\ge1-\sqrt a$, and contractivity give
\begin{equation}
\operatorname{Re}\langle y,Uy\rangle
\ge1-\sqrt a-2\delta-\delta^2.
\end{equation}
The expectation of the fixed readout $Y/M_*$ in $\Phi(\sigma_N)-\rho$ is precisely $(V/M_*^2)\operatorname{Re}\langle y,Uy\rangle$. At $\mathcal B\le1/(8b_N)$, $\sqrt a\le1/4$, so it is at least $31v_*/(64M_*^2)=c_*$. Trace duality proves~\eqref{eq:warm}. Concavity of the square root gives the same estimate for an expected-budget mixture, using the same state and readout. Clipping is used only to obtain a bounded physical witness; no Dirichlet-energy contraction under clipping is invoked.

\section{Coherent-assisted gap and full-spin mixing}\label{app:coherent}
\setcounter{equation}{0}
We prove Theorem~\ref{thm:coherent} in the stated window $0<b=\beta J\le1/2$, with odd $N\ge3$. The two jumps and their canonical correction are unchanged from the strict construction. Only the term $-i\omega[H,\cdot]$ is added.

\begin{figure}[t]
\centering
\includegraphics[width=0.90\textwidth]{pair_comparison.pdf}
\caption{Same-jump comparison at $\beta J=1/2$. (a) Saved high-precision covariance-drift gap evaluations for the coherently assisted family, and the analytic strict \emph{single-pair} ceiling $N^{-1}\tanh(1/2)^{2(N-1)}$. The latter is not the complete-cone cubic ceiling. (b) The same four evaluated points multiplied by $(N+1)^3$. No exponent is fitted; the all-size bounds are Theorem~\ref{thm:coherent}. Full-spin checks of the drift identification include $N=3,5$. Both panels use total-strength normalization, with $\nu_N=J/(N+1)^2$; physical gaps carry this additional factor.}\label{fig:comparison}
\end{figure}

\subsection{Every standing wave sees the endpoint-localized vector}
For $\theta_k=k\pi/(N+1)$, the energy basis is
\begin{equation}
\varphi_k(j)=\sqrt{\frac2{N+1}}\sin((j+1)\theta_k),\qquad
E_k=2J\cos\theta_k.
\end{equation}
Choose $u_0>0$. The endpoint case of~\eqref{eq:factorial}, normalization, and $|\sin((j+1)\theta)/\sin\theta|\le j+1$ give
\begin{equation}\label{eq:Goverlap}
\frac{(1-\eta_\tau)^2}{D_\tau}|\varphi_k(0)|^2
\le |\langle\varphi_k,u\rangle|^2
\le(1+\eta_\tau)^2|\varphi_k(0)|^2.
\end{equation}
Indeed, the contribution from all $j\ge1$, relative to $u_0\varphi_k(0)$, is at most
$e^{3\tau^2/2}\sum_{j\ge1}(j+1)\tau^j/j!=\eta_\tau$, while $u_0^2\ge D_\tau^{-1}$. At $\tau\le1/4$, this positive bound satisfies $\eta_\tau\le0.664498<1$. Thus no standing wave is missed, including the band-edge modes $k=1,N$ whose endpoint weights are smallest. The zero-energy mode near the middle of the one-particle band is not the bottleneck in this estimate.

In this basis let $f_k=e^{-\beta E_k/2}$ and $\alpha_k=\langle\varphi_k,u\rangle/\sqrt{\nu_0}$. The strict covariance drift has the same positive Cauchy similarity as Appendix~\ref{app:support}:
\begin{equation}\label{eq:Gcauchy}
B_{0,ij}=\frac{d_i\overline{d_j}}{f_i+f_j},\qquad
d_i=\alpha_i\sqrt{f_i(1+f_i^2)},\qquad
P_{ii}=\sqrt{\frac{f_i}{1+f_i^2}},\qquad \Tr B_0=1.
\end{equation}
The added Hamiltonian commutes with $P$, so the covariance drift, with its sign reversed, is similar to
\begin{equation}\label{eq:Gdrift}
A=\nu B_0+i\omega\diag(E_1,\ldots,E_N).
\end{equation}
This drift is the matrix entering the covariance equation and the operator-space normal form; no closed Heisenberg equation for the physical odd operators $c_j$ is being assumed. The full-spin quasi-free normal form includes both operator-parity sectors~\cite[Propositions 4--6]{BarthelZhang}. If $\lambda_j$ are the eigenvalues of $A$, its Liouvillian eigenvalues are
\begin{equation}\label{eq:Gfullspec}
-\sum_{j=1}^N(m_j\lambda_j+n_j\overline{\lambda_j}),
\qquad m_j,n_j\in\{0,1\}.
\end{equation}
The terms with $\sum_j(m_j+n_j)$ even and odd belong to the respective operator-parity sectors. Their union is the spectrum on the full spin algebra. In particular the full-spin gap is $\min_j\operatorname{Re}\lambda_j$; a covariance-only calculation sees even products and can miss these slow odd modes.

\subsection{A relative positive-matrix perturbation estimate}
Let $B\ge0$, $\Tr B=\nu$, $E$ real diagonal with minimum spacing $\delta$, and $\Delta=\omega\delta\ge4\nu$. Normal resolvent inclusion and a homotopy from $B=0$ isolate one eigenvalue of $B+i\omega E$ in each radius-$\nu$ disk around $i\omega E_j$. For the eigenvalue assigned to $E_j$, the distance from the complementary unperturbed spectrum is at least $\Delta-\nu$. Since the complementary principal block of $B$ has norm at most $\nu$, a Neumann-series resolvent bound gives the Schur inverse norm at most $(\Delta-2\nu)^{-1}$. Positivity gives
\begin{equation}
\norm{B_{-j,j}}^2\le(B^2)_{jj}\le\nu B_{jj}.
\end{equation}
The scalar Schur equation therefore implies
\begin{equation}\label{eq:Grelative}
|\lambda_j-i\omega E_j-B_{jj}|
\le\frac{\nu B_{jj}}{\Delta-2\nu}\le\frac12 B_{jj},
\qquad \frac{B_{jj}}2\le\operatorname{Re}\lambda_j\le\frac{3B_{jj}}2.
\end{equation}
The relative factor $B_{jj}$ is essential; an absolute $O(\nu^2/\delta)$ estimate would not resolve the smallest mode. The tools here are standard normal-matrix resolvents and a Schur complement, specialized to a positive dissipative matrix.

Since $e^{-2b}\le f_k^2\le e^{2b}$, Eq.~\eqref{eq:Goverlap} and the normalization $\nu_0$ give
\begin{equation}
a_b|\varphi_k(0)|^2\le(B_0)_{kk}\le c_b|\varphi_k(0)|^2.
\end{equation}
The elementary standing-wave bounds are
\begin{equation}
\frac8{(N+1)^3}\le\min_k|\varphi_k(0)|^2
\le\frac{2\pi^2}{(N+1)^3},\qquad
\delta_N=4J\sin\frac{3\pi}{2(N+1)}\sin\frac\pi{2(N+1)}
\ge\frac{12J}{(N+1)^2}.
\end{equation}
For $\omega=1$ and $\nu_N=J/(N+1)^2$, one has $\delta_N\ge12\nu_N$, so the required separation $\Delta\ge4\nu_N$ holds uniformly. Apply~\eqref{eq:Grelative} to $B=\nu_NB_0$ to prove~\eqref{eq:coherent-gap}. This choice is sufficient for the estimate; it does not establish that dissipation must scale in this way for polynomial relaxation. Positivity of all real parts also establishes uniqueness of the stationary mode and primitivity. The same pair without $\omega H$ retains the strict ceiling~\eqref{eq:pair-ceiling}, with $\beta W_1/4\le b$. Its small strict Dirichlet gap has not changed into a polynomial one; the coherent-assisted evolution is not self-adjoint in that metric.

\subsection{Control of nonnormality}
On the circle of radius $\Delta/2$ about $i\omega E_j$, the resolvent of $A$ is bounded by $(\Delta/2-\nu)^{-1}$. Its rank-one Riesz projector consequently satisfies
\begin{equation}
\norm{\Pi_j}\le\frac{\Delta/2}{\Delta/2-\nu}\le2.
\end{equation}
Choose unit right eigenvectors as columns of $V$. Each dual left row has norm at most two, hence
\begin{equation}
\norm V\le\sqrt N,\qquad\norm{V^{-1}}\le2\sqrt N.
\end{equation}
Rescale $P$ so that $\norm P=1$; then $\norm{P^{-1}}\le\sqrt{\cosh b}$. The real Majorana covariance drift is unitarily equivalent to the direct sum of the complex covariance drift and its conjugate. It has a diagonalizer $S$ satisfying
\begin{equation}\label{eq:Gdiag}
\norm S\le\sqrt N,\qquad\norm{S^{-1}}\le2\sqrt{N\cosh b}.
\end{equation}
Coincidences between eigenvalues in the two conjugate blocks do not create Jordan blocks, because the blocks are diagonalized separately.

\subsection{From the two-parity normal form to trace mixing}
We now use the canonical superoperator ladders of Barthel and Zhang~\cite[Eqs. (49), (51), (57)]{BarthelZhang}; this step is needed in addition to the one-particle spectrum. Denote the original Hilbert--Schmidt creation and annihilation superoperators by $\mathfrak c_j^\dagger,\mathfrak c_j$, each of norm one, to distinguish them from physical fermions. If $\Gamma_\infty$ is the steady covariance, $\norm{\Gamma_\infty}\le1/2$. In the even sector the transformed ladders have the form
\begin{equation}
\mathfrak d=S^{-1}(\mathfrak c-2i\Gamma_\infty\mathfrak c^\dagger),
\qquad\mathfrak d'=S^{\mathsf T}\mathfrak c^\dagger.
\end{equation}
The odd-sector formulas exchange the original ladders and have the same norm estimates. For an annihilation ladder, the row $\ell^1/\ell^2$ inequality gives at most $2\sqrt{2N}\norm{S^{-1}}\le4\sqrt2 N\sqrt{\cosh b}$; the creation ladders obey the smaller bound $\sqrt{2N}\norm S$. Thus every transformed ladder in either sector is bounded by
\begin{equation}
\Lambda_N=8N\sqrt{\cosh b}.
\end{equation}
The right vacua are $\rho$ and $\Pi\rho$, of Hilbert--Schmidt norm at most one. The left vacua are $\Id$ and $\Pi$, of norm $\sqrt{2^N}$. Products of at most $2N$ ladders generate the complete $4^N$-dimensional biorthogonal eigenoperator basis, including odd operators. Each rank-one spectral projector has norm at most $\sqrt{2^N}\Lambda_N^{4N}$. Summing all nonstationary projectors gives
\begin{equation}
\norm{e^{s\mathcal L}-\Pi_\rho}_{2\to2}
\le4^N\sqrt{2^N}\Lambda_N^{4N}e^{-gs},\qquad
\Pi_\rho(T)=\rho\Tr T.
\end{equation}
For states $\norm\sigma_2\le1$, and $\norm T_1\le\sqrt{2^N}\norm T_2$. Combining these inequalities with trace contractivity proves~\eqref{eq:coherent-mixing-error}. Inserting the gap lower bound gives~\eqref{eq:coherent-mixing}. Although the prefactor is large, its logarithm is $O_b(N\log N)$, yielding the stated polynomial sufficient time. No sharp mixing exponent, efficient synthesis of the jumps, or circuit complexity follows from this norm estimate.

\clearpage
\setlength{\bibsep}{2pt}

\end{document}